\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx,flushend}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={Nonlinear heat probing from a fixed port: acquired algebras, quotient recovery, and visibility limits},pdfauthor={Mark Gladden},pdfsubject={CXS61-06y / Cumulative research manuscript through DRE6}}
\graphicspath{{figures/}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\DeclareMathOperator{\Vol}{Vol}

\DeclareMathOperator{\Res}{Res}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\one}{\mathbf 1}
\newcommand{\Pz}{\mathcal P_0}
\newcommand{\Kz}{\mathcal K_0}
\newcommand{\Ab}{\mathcal A_b}
\newcommand{\Dt}{\mathcal D_{\mathrm{time}}}
\newcommand{\Dc}{\mathcal D_{\mathrm{const}}}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Db}{\mathcal D_b}
\newcommand{\Pd}{\mathcal P_{\mathrm d}}
\newcommand{\Kd}{\mathcal K_{\mathrm d}}
\newcommand{\Pp}{\mathcal P_{\mathrm p}}
\newcommand{\Kp}{\mathcal K_{\mathrm p}}
\DeclareMathOperator{\diag}{diag}

\title{Nonlinear heat probing from a fixed port:\\acquired algebras, quotient recovery, and visibility limits}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{8 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
We study quadratic diffusion with one fixed, unknown spatial profile used for both scalar actuation and integrated observation. The controls are temporal forcing and spatially uniform loss; the reaction coefficient is calibrated. Exact response germs on all finite horizons determine moments and heat-propagation forms of an acquired differential feature algebra. The proof combines finite reaction-polynomial continuation, one- and two-interval coefficient selection, finite source-word substitution, and right heat-gap derivatives on a finite Sobolev scale. Complete feature spaces give classwise geometric uniqueness; heat-invariant closures give measured quotients. A product-compatible finite-spectral condition yields quotient recovery for finite graphs, finite Fourier profiles on flat tori, and finite harmonic profiles on round spheres. \par
These ideal statements do not imply uniform stability: near-constant positive ports can hide a fixed quotient spectral-gap difference in an arbitrarily small full nonlinear response. Conversely, on an explicitly calibrated three-parameter five-vertex family, complete first and second responses agree while three fixed scalar readings from one small nonnegative smooth forcing trajectory identify the hidden block globally. An isospectral subfamily isolates changing return weights. The sufficient unit-calibration design has time scale about $5.4\times10^{-25}$ and amplitude about $10^{-314}$, so this is an existential inverse, not a practical protocol. \par
Eight Lean modules check finite algebra and conditional error composition; the analytic acquisition, physical dynamics and full inverse theorem remain outside that formal scope.
\end{abstract}
\vspace{0.6em}
\begin{center}\footnotesize Research draft. Exact acquisition, conditional finite-family inversion, and scoped finite-algebra verification are distinguished throughout; no exhaustive priority clearance is claimed.\end{center}
\vspace{0.6em}]

\section{Introduction}\label{sec:intro}
A local nonlinearity can reveal directions absent from the linear response of a fixed scalar port. There are nevertheless three different questions: which nonlinear spatial quantities are determined by an ideal response germ, which quotient those quantities identify, and whether actual noisy readings separate a declared family. We treat these questions separately.

The acquisition starts with moments of $H_tb$ and forms $\langle p,H_tq\rangle$. A short reaction interval sums interaction histories into a power; a second interval and a multidegree selection force exactly one earlier factor. Finite derivation words then substitute polynomial and differential source directions inside the same zero-state scalar experiment. These are identities between coefficients and limits, not new actuators. The unbounded heat generator enters only through right derivatives on a finite Sobolev scale.

The resulting algebra supports classwise geometric and quotient conclusions, including an arbitrary finite-graph endpoint. It does not automatically close the arbitrary smooth-profile continuum problem. Nor does exact identification imply a uniform inverse modulus. An all-horizon physical-output estimate exhibits weak-contrast instability inside an exactly identifiable class. A separate, fully calibrated five-node family admits a global inverse from three actual readings, with deliberately conservative and extraordinarily impractical sufficient scales.

Sections~\ref{sec:access}--\ref{sec:quotient} establish the basic acquisition and geometric endpoints. Section~\ref{sec:differential} enlarges the acquired source algebra and states the finite-spectral and graph consequences. Sections~\ref{sec:invisible} and~\ref{sec:weak} delimit invisibility and stability. Section~\ref{sec:hidden} gives the finite-family physical inverse, with its analytic constants proved in the appendices. Section~\ref{sec:limits} separates formal coverage, inherited principles and unresolved questions.

\paragraph{Relation to prior work.}
Nonlinear inverse problems with restricted observations are established. Tzou recovers geometry from a nonlinear wave response at a single point while varying sources in a spatial neighborhood~\cite[Theorem~1.1]{tzou}. Salo and Tzou use higher linearization with point or integrated boundary observations and spatially variable boundary input~\cite[Theorems~1.1--1.2]{salotzou}. Helin, Lassas, Ylinen, and Zhang encode many spatial profiles in one heat or fractional-diffusion experiment and observe on an open set~\cite[Theorems~1 and~3]{helin}. A single record or receiver in these results is not the fixed rank-one spatial input and output used here.

Volterra kernels and identification of quadratic systems are also established. Karachalios et al. explicitly distinguish measured symmetric kernels from regular kernels and do not give a generally sufficient finite kernel order~\cite[Sections~2.4.1 and~2.5]{karachalios}. Our coefficient selection is a particular acquisition argument within this framework. The endpoint from multiplication and the Laplacian to geometry is standard; Schildkraut and Speciel record it, with a proof and historical qualification~\cite[Theorem~1.2 and Appendix~A]{schildkraut}. We do not claim that endpoint, moment reconstruction, unique continuation, or transversality as new.

Two close comparisons limit the contribution. Tian's compression covariance identity already supplies the leakage test used below~\cite[Lemma~2.2]{tian}. Greb\'ik and Rocha relate tree statistics, invariant measured quotients, and Markov intertwining for graphons~\cite[Theorem~1.2]{graphons}. Applying such an equivalence to heat-time-coloured, profile-decorated trees still requires both a hypothesis comparison and acquisition of the relevant trees. Neither is replaced by a formal analogy. Finite-dimensional nonlinear realization results, such as Jakubczyk's~\cite{jakubczyk}, do not automatically apply to irreversible infinite-dimensional heat dynamics.

The current C145 manuscript~\cite{c145} identifies every cyclic source on at most five vertices against all cyclic competitors from first and second response at \emph{fixed} loss, and gives additional arbitrary-size spectral and quadratic-Krylov regimes. Cyclicity is a substantive hypothesis: the five-node family studied here has a three-dimensional linear port space. Its complete symmetric nullspace contains the same formal fixed-loss numerator used in the original version of this work, after a variable shift (Appendix~\ref{app:resolvent}). Thus loss variation is a sufficient acquisition resource here, not a proved necessary resource for physical identification. The precise scope of unresolved priority comparisons is stated in Section~\ref{sec:limits}.

\section{Model and main statements}\label{sec:model}
Let $(M,g)$ be a connected closed smooth manifold, $A=-\Delta_g\geq0$, and $H_t=e^{-tA}$. Volume measure is not normalized. The unknown profile $b\in C^\infty(M;\R)$ satisfies $\int_M b\,dV>0$. The known constant $\kappa\ne0$ is spatially uniform. Starting from zero, the equation and observation are
\begin{equation}\label{eq:model}
\begin{aligned}
\partial_tu+Au+\mu(t)u+\kappa u^2&=b f(t),\\
y(t)&=\ip bu,\qquad u(0)=0.
\end{aligned}
\end{equation}
Only the scalar functions $f$ and $\mu$ vary. For every finite $T$, the data $\Dt$ contain the germ at $f=0$ of the response for smooth temporal sources and smooth loss profiles in a $C^\infty([0,T])$ neighborhood of a fixed $\mu_*>0$. Equality means equality for identical controls in a common such neighborhood, on each finite horizon. The neighborhood in $f$ may depend on the horizon and the loss. Equivalently for our arguments, all forcing derivatives in all smooth temporal directions are known. Local analyticity in forcing, proved below, makes this formulation consistent with response germs.

The smaller data set $\Dc$ consists only of first and second forcing derivatives for constant losses in an open positive interval and all finite horizons. Only Appendix~\ref{app:resolvent} uses $\Dc$.

\paragraph{Four information contracts.}
The conclusions below use different data and comparison classes.
\begin{enumerate}
\item \emph{Exact response germs.} Variable loss, all finite horizons and all finite forcing orders give moment/propagation acquisition (Theorems~\ref{thm:acquisition} and~\ref{thm:differential}). Geometric or quotient identification requires the stated completeness, invariance or finite-spectral hypothesis in \emph{both} systems; it does not exclude an unrestricted ambient competitor.
\item \emph{Bounded graph size.} Under the same ideal contract, with \emph{both} graphs having at most $n$ vertices, forcing orders through $3\cdot2^{n-1}$ suffice for the measured quotient (Corollary~\ref{cor:graphcap}). All required temporal data and limits remain available; this is not a finite recording count.
\item \emph{Raw physical records.} Bounded forcing and a common positive lower loss bound give an all-horizon output norm. Within an exactly identifiable class, near-constant ports preclude a class-uniform quotient-gap modulus in that norm (Theorem~\ref{thm:weak}). This deterministic bounded-error topology is different from exact differentiated germs.
\item \emph{Calibrated finite family.} Both compared parameters lie in the specified three-dimensional box, with family, port, reaction, loss, waveform, times, amplitude and output scale known. Three actual scalar readings give the existential global separation of Theorem~\ref{thm:three}. Its error bound assumes uniform forward-error and residual guarantees; it provides neither useful noise tolerance nor identification among arbitrary unknown graphs.
\end{enumerate}

Define
\begin{equation}\label{eq:spaces}
\begin{aligned}
h_t&=H_tb,\quad t>0,\\
\Pz&=\R[h_t:t>0],\qquad \Kz=\overline{\Pz}^{\,L^2}.
\end{aligned}
\end{equation}
The algebra is unital. Positive rational times generate the same $L^2$ closure. Let $\Ab$ be the smallest $C^\infty$-closed unital subalgebra containing $b$ and invariant under every $H_t$, $t>0$. In general $\Pz$ need not already be heat invariant, and $\Kz$ need not equal the $L^2$ closure of $\Ab$.

\begin{theorem}[Moment and propagation acquisition]\label{thm:acquisition}
The data $\Dt$ determine $\Vol(M)$, all integrals of labelled heat-feature polynomials, and
\begin{equation}\label{eq:B}
B_t(p,q)=\ip p{H_tq},\qquad p,q\in\Pz,\quad t>0.
\end{equation}
This is an exact determination statement with all finite forcing orders. It does not assume simple spectrum, linear cyclicity, or independent preparation of $p$ or $q$.
\end{theorem}

\begin{theorem}[Uniqueness within the full-feature class]\label{thm:full}
Suppose two systems satisfying \eqref{eq:model}, with the same calibrated $\kappa$, have equal $\Dt$ and satisfy $\Kz^{(i)}=L^2(M_i)$ for \emph{each} $i=1,2$. There is a Riemannian isometry $\Phi:M_2\to M_1$ with $b_2=b_1\circ\Phi$.
\end{theorem}
This is not a certificate that an unknown system has no incomplete competitor. Section~\ref{sec:invisible} gives explicit competitors outside the full-feature class.

\begin{theorem}[Heat-invariant measured quotient]\label{thm:quotient}
Restrict both systems to the class in which $H_t\Kz\subset\Kz$ for every $t>0$. Then
\begin{equation}\label{eq:Ab}
\Ab=C^\infty(M)\cap\Kz.
\end{equation}
Within this class, equality of $\Dt$ is equivalent to an isomorphism between the two $\Ab$ preserving $1$, $b$, multiplication, the $L^2$ inner product, and all restricted heat maps. This measured smooth algebra need not be the function algebra of a smooth quotient manifold.
\end{theorem}
The hypotheses in Theorems~\ref{thm:full} and~\ref{thm:quotient} are different. Heat invariance is an exact property of the acquired operators, as shown in Section~\ref{sec:quotient}. It does not certify ambient completeness. The residual localized-profile result appears as Theorem~\ref{thm:generic}.

\section{Finite coefficient access}\label{sec:access}
\subsection{Response germs in a fixed Sobolev space}
Fix $T<\infty$ and $s>d/2$, where $d=\dim M$. Use the spectral Sobolev norm on $H^s(M)$, so $H_t$ is a contraction and
$\norm{vw}_{H^s}\leq C_s\norm v_{H^s}\norm w_{H^s}$.
For bounded $\mu$ on $[0,T]$, the linear propagator is
$e^{-\int_r^t\mu}H_{t-r}$, uniformly bounded on this interval. The mild map for \eqref{eq:model} on $C([0,T];H^s)$ sends a sufficiently small ball to itself and is a contraction: its quadratic Lipschitz constant is bounded by a fixed multiple of $T$ times the ball radius. Small $\norm f_{L^1(0,T)}$ makes the source term fit that ball. The analytic implicit-function theorem, or the convergent quadratic fixed-point expansion, gives analytic dependence on $f$ near zero. No global-in-amplitude solution is used.

For smooth $b,f,\mu$, the same construction can be made at every fixed higher Sobolev order. Uniqueness makes the solutions agree; in particular each finite forcing jet is smooth in space. We will fix the required order before any pulse limit. A common nonzero forcing radius as the pulse narrows or the jet order grows is neither needed nor asserted.

\subsection{Loss-induced reaction coefficient}
Put
\begin{equation}\label{eq:gauge}
\begin{aligned}
M_\mu(t)&=\int_0^t\mu(r)\,dr,&v&=e^{M_\mu}u,\\
F&=e^{M_\mu}f,&q&=\kappa e^{-M_\mu}.
\end{aligned}
\end{equation}
Then the known rescaling of the observation gives
\begin{equation}\label{eq:virtual}
\partial_tv+Av+q(t)v^2=bF(t),\qquad Y=\ip bv=e^{M_\mu}y.
\end{equation}
For each loss, $f=e^{-M_\mu}F$ is an allowed scalar input. Thus the same transformed forcing $F$ may be compared across losses. The sign of physical $q$ is fixed by $\kappa$, and $q(0)=\kappa$.

For $F=\varepsilon F_0$, write the ordinary Taylor expansion $v=\sum_{n\geq1}\varepsilon^n v_n$. The recursion is
\begin{equation}\label{eq:jets}
\begin{aligned}
v_1(t)&=\int_0^t H_{t-r}bF_0(r)\,dr,\\
v_n(t)&=-\int_0^t H_{t-r}q(r)
\sum_{i=1}^{n-1}v_i(r)v_{n-i}(r)\,dr.
\end{aligned}
\end{equation}
An induction shows that $v_n$ is a continuous homogeneous polynomial of degree $n-1$ in $q$. Continuity follows from the Sobolev product bound and the $L^1$ norm of $q$. Polarizing the source gives the same statement at each total forcing degree.

\begin{lemma}[Finite-order virtual evaluation]\label{lem:virtual}
Fix a finite forcing order, finitely many smooth source directions, and a finite horizon. The physical data determine that coefficient evaluated at every smooth reaction profile which agrees with $q_*(t)=\kappa e^{-\mu_*t}$ near the time endpoints. In particular they determine profiles that vanish during the active experiment except on finitely many prescribed smooth reaction intervals, provided the first source and final observation are away from the endpoint tapers.
\end{lemma}
\begin{proof}
For any finite collection $\psi_j\in C_c^\infty((0,T))$, set $q_a=q_*+\sum_j a_j\psi_j$. For sufficiently small $a$, $q_a/\kappa>0$ and $\mu_a=-q_a'/q_a$ lies in the stipulated neighborhood of $\mu_*$. The coefficient in \eqref{eq:jets} is a finite polynomial in $a$. Its values on this open neighborhood determine it on the whole affine span by the real polynomial identity theorem.

For a desired virtual profile take the direction $\psi=q_{\mathrm{vir}}-q_*$. Choose $q_{\mathrm{vir}}=q_*$ near $0$, taper to zero before the first source, place the desired intervals, and restore $q_*$ only after the observation. Enlarge the finite horizon if needed. Before the first source, every forcing jet is zero, so the initial taper has no effect. Causality removes the final taper. Each direction is fixed before the small physical parameter neighborhood is chosen; that neighborhood may shrink with a narrowing pulse. The extrapolated value need not correspond to a physical loss profile.
\end{proof}

\subsection{The finite-jet narrow-interval limit}
\begin{lemma}[Reaction and source pulse limits]\label{lem:pulse}
Fix $s>d/2$ and a finite total forcing degree $N$. The incoming jet $z_\delta(\alpha)$ is a polynomial in source amplitudes, truncated at degree $N$, with $z_\delta(0)=0$. Assume each coefficient converges in $H^s$ to the corresponding coefficient of $z(\alpha)$; in particular $z(0)=0$. Let $\rho\in C_c^\infty((0,1))$ have integral one. In a source-free interval $[a,a+\delta]$, use the virtual coefficient
$q_\delta(t)=\theta\delta^{-1}\rho((t-a)/\delta)$.
At each degree at most $N$, its endpoint map tends in $H^s$ to the corresponding coefficient of
\begin{equation}\label{eq:R}
R_\theta(z)=\frac{z}{1+\theta z}
=\sum_{k\geq0}(-\theta)^kz^{k+1}.
\end{equation}
These assertions concern only the truncated jet. In a reaction-free interval, a source pulse $F_\delta(t)=\gamma\delta^{-1}\rho((t-a)/\delta)$, with the same fixed bump $\rho$, tends to addition of $\gamma b$ at the limiting pulse time. Finitely many separated pulses may be composed with positive heat waits.
\end{lemma}
\begin{proof}
Set $r=(t-a)/\delta$. For one source variable the rescaled coefficients $w_{n,\delta}$ satisfy
\begin{equation}\label{eq:rescaled}
\begin{aligned}
w_{n,\delta}(r)={}&H_{\delta r}z_{n,\delta}\\
&-\theta\int_0^r\rho(\sigma)H_{\delta(r-\sigma)}S_{n,\delta}(\sigma)\,d\sigma,\\
S_{n,\delta}(\sigma)={}&\sum_{i=1}^{n-1}w_{i,\delta}(\sigma)w_{n-i,\delta}(\sigma).
\end{aligned}
\end{equation}
where the incoming coefficients $z_{n,\delta}$ converge in $H^s$ and are bounded. Induction bounds each $\sup_r\norm{w_{n,\delta}(r)}_{H^s}$ uniformly in $\delta$: the right side involves only lower coefficients, the fixed $L^1$ norm of $\rho$, and bounded $\theta$. This is a finite triangular recursion, not a nonlinear finite-amplitude estimate.

Replace each heat operator in \eqref{eq:rescaled} by the identity. Inductively the solutions of the resulting recurrence are continuous $H^s$-valued functions. Strong continuity of $H_t$, uniformly on a compact set of $H^s$ vectors, makes the difference of the two recurrences tend to zero uniformly in $r$. The product bound handles differences of lower coefficients; dominated convergence handles the remaining integrals. This proves convergence at every fixed order. The limiting formal equation is $\partial_r w=-\theta\rho(r)w^2$; its finite Taylor coefficients are exactly those of $R_{\theta\int_0^r\rho}(z)$.

The multivariate assertion follows by the same induction over total degree, or by finite polarization. For the source pulse, Duhamel's formula adds $\gamma\int_0^1\rho(r)H_{\delta(1-r)}b\,dr$ to the heat-propagated incoming jet. Since $\norm{F_\delta}_{L^1}=|\gamma|\norm\rho_{L^1}$, strong continuity gives the limit $\gamma b$ and leaves the limiting incoming jet unchanged. Applying these results successively proves the finite composition assertion. Pulse endpoints can be chosen to converge to fixed distinct times, so all other heat waits stay positive.
\end{proof}
For these zero-state experiments, each fixed total forcing degree gives polynomials in the finitely many reaction areas, of degree bounded independently of pulse width. Evaluation on a fixed finite interpolation grid therefore upgrades the preceding convergence to convergence of every area coefficient.

In every application the order is forcing differentiation, finite polynomial determination, narrow-pulse coefficient limit, and only then a long observation limit. Formula~\eqref{eq:R} is used as a finite series. Its finite-amplitude pole is not part of the experiment.

\section{Moments and propagation pairings}\label{sec:acquisition}
\subsection{One interval and absolute calibration}
At a time $a$ choose early source pulses at $a-t_j>0$, with $t_j>0$, and no active virtual reaction before $a$. Their incoming first-order state is
\begin{equation}\label{eq:X}
\varepsilon X,\qquad X=\sum_j\alpha_jh_{t_j}.
\end{equation}
The coefficient of $\varepsilon^N\theta^{N-1}$ after a reaction interval of area $\theta$ is $(-1)^{N-1}X^N$. Observe after an additional reaction-free heat wait $L$. Lemmas~\ref{lem:virtual}--\ref{lem:pulse} determine
\begin{equation}\label{eq:one}
(-1)^{N-1}\ip{H_Lb}{X^N}.
\end{equation}
Connectedness and the spectral gap above constants imply $H_Lb\to c\one$ in $C^\infty$, where $c=\Vol(M)^{-1}\int b>0$. Hence the record determines $c\int X^N$. Polarization in the $\alpha_j$ gives $c$ times every mixed moment of positive degree. All coefficients here are ordinary Taylor coefficients. For instance, the coefficient of $\alpha^r\beta^s$ in $(\alpha h_t+\beta h_u)^{r+s}$ is $\binom{r+s}{r}h_t^rh_u^s$; conversion from derivatives divides by the corresponding factorials.

The scale $c$ is itself determined. The first response gives $\ell(t)=\ip b{H_tb}$ from narrowing a scalar source pulse, and therefore
\begin{equation}\label{eq:calibration}
\begin{aligned}
L_0&=\lim_{t\to\infty}\ell(t)=c^2\Vol(M)>0,\\
J_2(t)&=c\int h_t^2,\qquad
\lim_{t\to\infty}J_2(t)=c^3\Vol(M),\\
c&=\frac{\lim_{t\to\infty}J_2(t)}{L_0},\qquad
\Vol(M)=\frac{L_0}{c^2}.
\end{aligned}
\end{equation}
Here $J_2$ is the sign-corrected coefficient in \eqref{eq:one}. The root limit producing $J_2(t)$ precedes the feature-age limit $t\to\infty$. Dividing by $c$ fixes every moment and the degree-zero integral. The known $\kappa$ has already been incorporated in $q$ and the interval areas; no unknown reaction scale is discarded.

\subsection{Two intervals force a single early factor}
Use an early state $\varepsilon X$, an interval of area $\theta$, a heat wait $\tau$, and late scalar pulses which at the second interval produce
$\delta W=\delta\sum_j\beta_jh_{s_j}$ with $0<s_j<\tau$. Apart from the two intervals the virtual reaction is zero. The finite coefficient state after the second interval is that of
\begin{equation}\label{eq:two}
R_\eta\bigl(H_\tau R_\theta(\varepsilon X)+\delta W\bigr).
\end{equation}
For $n\geq1$ and $m\geq0$, extract the ordinary coefficient
$[\varepsilon^n\delta^m\theta^{n-1}\eta^m]$.
The $\eta^m$ term is $(-1)^m$ times the $(m+1)$st power of the argument. Its $\delta^m$ coefficient must use $m$ late factors and exactly one early factor. Consequently the selected spatial coefficient is
\begin{equation}\label{eq:selection}
(m+1)(-1)^{n+m-1}W^m H_\tau(X^n).
\end{equation}
A long root wait, followed by division by $c$ and by the known nonzero prefactor, determines $\int W^mH_\tau(X^n)$. Polarizing the early and late source weights separately gives \eqref{eq:B} for nonconstant monomials whenever $\tau$ exceeds every late feature age. Terms involving the unit use $H_t\one=\one$ and the already acquired moments.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{two_intervals.pdf}
\caption{Coefficient protocol, not an extra physical control. The two reaction intervals are virtual evaluations justified after forcing differentiation. Selecting $\delta^m\eta^m$ leaves exactly one early factor. The long root wait is taken after the finite-jet pulse limits. All spatial input remains proportional to $b$.}\label{fig:two}
\end{figure}

Fix the labelled polynomials $p,q$. Their pairing $z\mapsto\ip p{e^{-zA}q}$ is holomorphic for $\Re z>0$ by the spectral theorem, with locally bounded derivatives. Thus equality on the directly accessible half-line extends to every $t>0$. This continuation never evaluates negative heat time. It is an exact identity argument and supplies no noise-stable algorithm. Together with \eqref{eq:calibration}, this proves Theorem~\ref{thm:acquisition}.

\section{From acquired moments to geometry}\label{sec:reconstruction}
\subsection{The common measured feature algebra}
Enumerate the positive rational times by $(r_j)_{j\geq1}$ and let $\mathcal S$ be the completed sigma-algebra generated by $(h_{r_j})_j$. For each finite tuple, the two systems' feature ranges have compact union in a finite-dimensional Euclidean space. Equality of all polynomial moments and Stone--Weierstrass therefore give equality of their finite-dimensional pushforward measures, including their total mass. Cylinder sets then determine a common finite measure $\nu$ on the countable product $\R^\N$.

Pullback by the feature map identifies $L^2(\nu)$ with $L^2(M,\mathcal S,dV)$. Indeed, bounded cylinder functions are dense by finite-coordinate conditional expectations, and polynomials are dense in each finite-coordinate $L^2$ by compact support. Thus
\begin{equation}\label{eq:measurealgebra}
\Kz=L^2(M,\mathcal S,dV).
\end{equation}
For two systems with equal moments this construction gives a canonical unitary $U:\Kz^{(1)}\to\Kz^{(2)}$. It sends each labelled feature polynomial to its counterpart, sends $1$ to $1$, and is an isomorphism of the corresponding bounded-function algebras. This last assertion is stronger than being a Hilbert-space isometry: both pullbacks represent bounded functions on the \emph{same} finite measure space. No closure under products of arbitrary unbounded $L^2$ elements is asserted.

\subsection{Proof of full-feature uniqueness}
Under the two completeness hypotheses, \eqref{eq:measurealgebra} is the whole ambient $L^2$ space, modulo null sets, in both systems. Equality of the forms $B_t$ gives, first on polynomials and then by density,
\begin{equation}\label{eq:intertwine}
UH_t^{(1)}=H_t^{(2)}U,\qquad t>0.
\end{equation}
Hence $U$ intertwines the self-adjoint generators and all their power domains. Elliptic regularity on a closed manifold yields
\begin{equation}\label{eq:smooth}
C^\infty(M)=\bigcap_{k\geq0}D(A^k),
\end{equation}
with the usual smooth topology given by the graph norms. The unitary therefore restricts to a bijective smooth-function algebra map. Bounded multiplicativity from the preceding subsection applies in particular to all smooth functions.

For completeness, any unital real algebra character of $C^\infty(M)$ is point evaluation. If its maximal kernel had no common zero, compactness would give finitely many kernel elements $f_j$ with $\sum_jf_j^2>0$ everywhere. Multiplying by the reciprocal would put $1$ in the kernel, a contradiction. The kernel is therefore that of evaluation at a point. Apply this to evaluation after $U$, and to $U^{-1}$, to obtain inverse maps between the manifolds. Local coordinates multiplied by cutoffs show that both maps are smooth. Thus $Uf=f\circ\Phi$ for a diffeomorphism $\Phi:M_2\to M_1$.

Intertwining $A$ and multiplication transports
\begin{equation}\label{eq:gamma}
\Gamma(f,h)=\tfrac12\bigl(fAh+hAf-A(fh)\bigr)
=\ip{\nabla f}{\nabla h}_g.
\end{equation}
It follows, by testing coordinate functions, that $\Phi$ preserves the metric. Finally $h_t\to b$ in $L^2$ as $t\downarrow0$, so $Ub_1=b_2$. This proves Theorem~\ref{thm:full}. These reconstruction steps are established mathematics~\cite{schildkraut}; the acquisition of the multiplicative measured algebra and \eqref{eq:B} is the issue resolved here.

\subsection{Completeness without point separation}
On a circle with angular coordinate $\vartheta$, take
$b=c+\cos\vartheta+a\sin(2\vartheta)$, with $a\ne0$ and $c>1+|a|$. The linear heat features span $1,\cos\vartheta,\sin(2\vartheta)$: their three distinct exponential coefficients are linearly independent as functions of positive time. The map
$(\cos\vartheta,\sin(2\vartheta))$ is injective except at $\vartheta=\pm\pi/2$. Off these two points,
$\sin\vartheta=\sin(2\vartheta)/(2\cos\vartheta)$.
It therefore generates the full completed measure algebra and $\Kz=L^2$. Its initial continuous algebra does not separate the exceptional pair. This illustrates repeated eigenspaces and the distinction between pointwise separation and $L^2$ completeness, not uniqueness against arbitrary ambient competitors.

\section{Localized profiles with complete heat features}\label{sec:generic}
\begin{theorem}[Residual localized nonnegative profiles]\label{thm:generic}
Fix a connected closed smooth $d$-manifold with $d\geq1$ and a compact set $K\subset M$ with nonempty interior. In
\[
\mathcal X_+=\{b\in C_K^\infty(M):b\geq0,\ b\not\equiv0\},
\]
with its relative smooth topology, a residual set of profiles has a finite list of positive heat times for which $x\mapsto(H_{t_j}b(x))_j$ is a smooth embedding. In particular its polynomial heat features are uniformly dense in $C(M)$ and dense in $L^2(M)$. The list and its length may depend on $b$ and $M$.
\end{theorem}
\begin{proof}
Let $E_\lambda(x,z)$ be the smooth kernel of the projection onto the entire $\lambda$ eigenspace. For $x\ne y$, infinitely many distinct eigenvalues have
\[
k_\lambda^{x,y}(z)=E_\lambda(x,z)-E_\lambda(y,z)\not\equiv0.
\]
Otherwise the distribution $\delta_x-\delta_y$ would have finite spectral support and hence be smooth, which it is not. For any unit tangent vector $v$ at $x$, the same argument for the derivative of a delta distribution gives infinitely many nonzero
$j_\lambda^{x,v}(z)=d_xE_\lambda(x,z)[v]$.

Every finite set of nonzero such kernels with distinct eigenvalues is linearly independent on every nonempty open set $V$. If a linear combination vanishes on $V$, apply the local differential polynomial $\prod_{\nu\ne\lambda}(A_z-\nu)$ to isolate each eigenfunction. Unique continuation~\cite{aronszajn} makes each isolated multiple zero globally; nonzeroness then makes its coefficient zero. This reasoning uses spectral projections, not simple eigenspaces.

We now fix the countable construction \emph{before} choosing a profile. On the pair manifold $Q=(M\times M)\setminus\mathrm{diag}$, select at each point $2d+1$ distinct nonzero difference kernels. The same tuple stays nonzero on a neighborhood. Choose a countable family of relatively compact coordinate neighborhoods whose compact subpatches $Q_j$ cover $Q$, each closure lying in one such neighborhood, and assign the corresponding tuple $\Lambda_j$ to it. This is possible by second countability and local compactness. Likewise cover the unit tangent bundle by compact coordinate patches $T_j$, with fixed tuples of $2d$ nonzero tangent kernels. These patches and tuples depend only on the manifold.

For a pair patch set
\[
F_b(x,y)=\bigl((E_\lambda b)(x)-(E_\lambda b)(y)\bigr)_{\lambda\in\Lambda_j}.
\]
The condition that $F_b$ never vanishes on $Q_j$ is open in $b$ by compactness. To prove density at an arbitrary $b\in\mathcal X_+$, choose $V\Subset\mathrm{int}(K)$ with $b\geq\beta>0$ on $\overline V$. Linear independence of the kernels on $V$ says that the map from $C_c^\infty(V)$ perturbations to the coordinates of $F_b$ is onto at every point of the patch. At each point choose finitely many test functions witnessing the rank. Compactness gives a finite union $g_1,\ldots,g_R$ of these functions whose combined parameter derivative has full rank on a neighborhood of $Q_j$.

Consequently $(a,x,y)\mapsto F_{b+\sum a_rg_r}(x,y)$ is a submersion on that neighborhood. Apply Sard's theorem to the projection of its zero submanifold onto the finite parameter space. Almost every sufficiently small $a$ gives a map transverse to zero. Its domain has dimension $2d$ and its target dimension $2d+1$, so its zero set is empty. Small parameters keep $b+\sum a_rg_r\geq0$, because every perturbation is supported in a fixed compact subset of $V$; they also meet any prescribed smooth neighborhood of $b$. Thus the no-zero set is relatively dense in $\mathcal X_+$. The identical argument on $T_j$ uses domain dimension $2d-1$ and target dimension $2d$.

The nonnegative cone is a closed subset of the Fr\'echet space $C_K^\infty(M)$, and removing zero gives a Baire open subspace. Intersecting the fixed countable collection of open dense no-zero sets gives a residual set. Its full spectral-projection family separates every distinct pair and every nonzero tangent vector. This is a finite-parameter Sard argument in the manner of standard transversality~\cite{abraham}, not an invocation of a Banach-manifold theorem on the cone.

If all heat features agree at two points, the expansion
$H_tb=\sum_\lambda e^{-t\lambda}E_\lambda b$ and uniqueness of its decaying coefficients give equality of every spectral-projection value. One can see this by successively multiplying by the smallest remaining exponential and sending $t\to\infty$; smooth spectral convergence controls the remainder. The same reasoning applies to directional derivatives. Thus the heat family separates points and tangents. Positive rational times suffice by continuity.

A finite subfamily spans the cotangent space everywhere, by compactness of the unit tangent bundle. Its map is an immersion and is injective on a neighborhood of the diagonal in $M\times M$. The complement of a smaller such neighborhood is compact, so finitely many further features separate those remaining pairs. The resulting finite map is an injective immersion of compact $M$, hence an embedding. Stone--Weierstrass on its compact image proves both density assertions.
\end{proof}
This is Baire genericity at fixed geometry and source region. It is not probability one under an unspecified distribution, a universal sampling-time list, or a test for an arbitrary unknown profile.

\section{Heat closure and quotient recovery}\label{sec:quotient}
The common feature Hilbert space and \eqref{eq:B} determine the positive self-adjoint contractions
$C_t=PH_t|_{\Kz}$, where $P$ is orthogonal projection onto $\Kz$. Tian's general compression covariance identity~\cite[Lemma~2.2]{tian} gives the equal-time formula
\begin{equation}\label{eq:defect}
\begin{aligned}
D_t&=C_{2t}-C_t^2=PH_t(I-P)H_tP|_{\Kz},\\
\ip p{D_tp}&=\norm{(I-P)H_tp}_{L^2}^2.
\end{aligned}
\end{equation}
All matrix elements of $C_t$, and hence this bounded-operator defect, are determined by the acquired forms. A single scalar coefficient is not the whole operator.

\begin{corollary}[A single positive time tests closure]\label{cor:onetime}
For any chosen $t_0>0$, $D_{t_0}=0$ on the \emph{entire} $\Kz$ if and only if $\Kz$ is invariant under every $H_s$, $s>0$. Equivalently, $\ip p{D_{t_0}p}=0$ for every $p\in\Pz$.
\end{corollary}
\begin{proof}
Write $T=(I-P)H_{t_0}P$. Formula~\eqref{eq:defect} gives $D_{t_0}=T^*T$. Its vanishing implies $H_{t_0}\Kz\subset\Kz$. Self-adjointness also preserves $\Kz^\perp$, so $P$ commutes with $H_{t_0}$. Continuous functional calculus on $[0,1]$ gives
$H_s=(H_{t_0})^{s/t_0}$, including at the possible spectral accumulation point zero. Therefore $P$ commutes with every $H_s$. The converse is immediate. A vanishing quadratic form on dense $\Pz$ extends by boundedness to all $\Kz$.
\end{proof}
The corollary is a standard functional-calculus consequence of Tian's identity, not an independent priority claim. It requires no inverse heat operator and yields no quantitative small-defect estimate.

The test cannot be restricted to $b$ or the linear heat-feature span. For every profile, $H_tb\in\Kz$ and $H_tH_sb=H_{t+s}b\in\Kz$. Hence \eqref{eq:defect} vanishes on $b$, on $1$, and on the closed linear span of all linear heat features, even when $\Kz$ is not heat invariant. Nonlinear polynomial tests are essential.

\subsection{Proof of the quotient theorem}
Assume heat invariance. Equation~\eqref{eq:measurealgebra} shows that products of smooth members of $\Kz$ remain in $\Kz$, since these functions are bounded and $\mathcal S$-measurable. Also $b\in\Kz$, as the limit of $h_t$. The smooth subspace $C^\infty\cap\Kz$ is $C^\infty$-closed, unital, multiplicative, and heat invariant. Minimality gives $\Ab\subset C^\infty\cap\Kz$.

Conversely let $f\in C^\infty\cap\Kz$ and choose $p_j\in\Pz$ converging to $f$ in $L^2$. For each $\epsilon>0$, heat smoothing gives
$H_\epsilon p_j\to H_\epsilon f$ in every smooth seminorm. Each approximant lies in $\Ab$, so $H_\epsilon f\in\Ab$. Taking $\epsilon\downarrow0$ in $C^\infty$ proves \eqref{eq:Ab}.

The restriction of $A$ to the reducing space $\Kz$ is self-adjoint. Its power domains have intersection $C^\infty\cap\Kz$, by the ambient elliptic identity \eqref{eq:smooth}. If the data agree, the moment unitary preserves bounded multiplication and intertwines the now genuine restricted semigroups $C_t$. It therefore identifies these intersections, proving the forward implication of Theorem~\ref{thm:quotient}.

For the converse, an isomorphism with the stated properties extends by the inner product to a unitary $U$ of the $L^2$ closures and intertwines the restricted generators. Smooth heat regularizations are a core for every power of each restricted generator. Thus $U$ maps $D((I+A_1)^k)\cap\Kz^{(1)}$ onto $D((I+A_2)^k)\cap\Kz^{(2)}$ continuously in their graph norms. Choose a common integer $k$ with $2k>\max\{\dim M_1,\dim M_2\}/2$. These graph spaces are $H^{2k}\cap\Kz$. Their products remain in $\Kz$ by \eqref{eq:measurealgebra}; the Sobolev product bound and smooth heat approximation extend multiplicativity of $U$ to them.

The small-forcing mild fixed-point argument of Section~\ref{sec:access} stays in these closed subspaces: heat propagation preserves them, $b$ belongs to them, and multiplication is bounded. The extended isomorphism carries each Picard iterate to its counterpart, because it carries $b$, multiplication, and heat. Convergence in the graph norm carries the solutions and preserves the output paired with $b$. Thus all response germs agree. This proves the reverse implication.

\section{Differential sources and enlarged quotients}\label{sec:differential}
The basic feature algebra can be enlarged without changing the physical source. Define $\Db$ as the smallest real linear space containing $b$ and closed under pointwise multiplication and $A$. A unit is not freely supplied as a source. It can belong to $\Db$ as a consequence, but constants in the observed unital algebra are otherwise handled by the original volume calibration. Put
\begin{equation}\label{eq:enlarged}
\begin{aligned}
\Pp&=\R[H_t(b^j):j\ge1,\ t>0],\\
\Pd&=\R[H_tp:p\in\Db,\ t>0],\\
\Kp&=\overline{\Pp}^{\,L^2},\qquad
\Kd=\overline{\Pd}^{\,L^2}.
\end{aligned}
\end{equation}
Thus $\Pz\subseteq\Pp\subseteq\Pd$. Expressions in $\Db$ are finite; no completion is included in their source definition.

\begin{theorem}[Differential feature acquisition]\label{thm:differential}
Under the model and exact data assumptions of Section~\ref{sec:model}, the data determine every labelled moment in $\Pd$ and every form $\langle p,H_tq\rangle$, $p,q\in\Pd$, $t>0$, with absolute volume normalization. Each requested quantity uses finitely many original forcing orders and finite coefficient limits, although no uniform order or finite experiment count is asserted over the whole algebra. The full-feature and heat-invariant-quotient conclusions of Theorems~\ref{thm:full} and~\ref{thm:quotient} hold with $\Kd$ in place of $\Kz$, retaining their hypotheses in both systems. The same statements hold for $\Kp$.
\end{theorem}

The proof is in Appendix~\ref{app:differential}. Its two identities, for constant-direction differentiation $D_p\Phi=D\Phi[p]$, are
\begin{equation}\label{eq:brackets}
[D_p,[D_q,L_Q]]=-2D_{pq},\qquad
[D_p,L]=-D_{Ap},
\end{equation}
where $Q(u)=-u^2$ and $L\Phi=D\Phi[-Au]$. These are elementary derivation identities, not new general control algebra. The contribution is their finite coefficient acquisition under the original loss-derived reaction constraint. Ordered Lie derivatives and generating series are classical~\cite{fliess,gray}; nonlinear saturation has substantial parabolic-control precedents~\cite{nersesyan}. Here no finite-amplitude commutator synthesis or approximate controllability theorem is invoked.

For a pure expression with $w$ leaves $b$ and $k$ applications of $A$, its expanded source word has $w$ source letters, $w-1$ reaction letters and $k$ heat-generator letters. These are weights of the chosen expression, not invariants of its evaluated function. With $R$ virtual source occurrences of total original weight $N$, the substitution adds $N-R$ reaction letters. Scaling the entire external reaction profile by $\lambda$ and extracting its homogeneous coefficient $\lambda^{R-1}$ at zero gives total reaction degree $N-1$, exactly the degree available at original forcing order $N$. Counting arbitrary derivatives at a nonzero reaction baseline instead would be invalid.

\begin{theorem}[A product-compatible finite-spectral class]\label{thm:finitespectral}
Suppose every element of $\Db$ has finite spectral support for $A$. Then $\Kd$ is heat invariant and
\[
\Ab=C^\infty(M)\cap\Kd.
\]
Within this class, equal original data identify the measured smooth unital algebra $\Ab$, its marked element $b$, and its restricted heat semigroup. Conversely an isomorphism preserving these objects preserves the response germs. Both comparison systems must satisfy the hypothesis. It holds for finite connected symmetric weighted graphs, finite Fourier profiles on flat tori, and finite spherical-harmonic profiles on round spheres.
\end{theorem}
\begin{proof}
For $p\in\Db$, interpolate $e^{-t\lambda}$ on its finite spectral support. The resulting polynomial gives $H_tp=P_{p,t}(A)p\in\Db$. Its coefficients are used to prove closure in each system, not assumed known for acquisition. Hence the unital closure of $\Db$ and its $L^2$ closure are heat invariant. Every source is the smooth limit of its heat features as $t\downarrow0$. Conversely, any smooth closed heat-invariant algebra containing $b$ contains $Ap$ by a right heat derivative and is closed under products. The smoothing argument in Section~\ref{sec:quotient} identifies the two smooth algebras. The known measured-algebra reconstruction and mild recursion then give the assertion and converse. Finite Fourier and spherical-harmonic sums remain finite under products and $A$; a general manifold with finite-spectral $b$ alone need not have this property.
\end{proof}

\begin{corollary}[Finite graph endpoint and forcing-order cap]\label{cor:graphcap}
For connected symmetric weighted graphs with at most $n$ vertices and $b$ of positive mean, forcing orders through $3\cdot2^{n-1}$ determine the measured quotient associated with the coarsest $b$-compatible external equitable partition. This comparison is within the stated size class and still allows all required temporal directions, loss profiles, horizons and exact limits. The bound is not a finite number of experiments.
\end{corollary}
The invariant cell-constant endpoint is the standard external equitable quotient~\cite[Section~II]{schaub}. In conventional graph notation $L=A$, with cell-indicator matrix $H$,
\[
LH=HL^\pi,\qquad L^\pi=(H^\top H)^{-1}H^\top LH.
\]
The diagonal $H^\top H$ supplies cell-size weights. The contribution here is acquisition from the response contract with the stated forcing-order bound, not this quotient endpoint.
\begin{proof}
A unital subalgebra of $\R^m$ is the cell-constant algebra of its equal-value partition: polynomial interpolation supplies the cell indicators. Its $A$-invariance says that the total edge weight from a vertex in a cell $C$ to each other cell $D$ is constant on $C$. Internal weights cancel in the Laplacian; ordinary adjacency equitability would be too strong. The inner product supplies cell masses and makes the quotient Laplacian reversible.

Set $V_0=\operatorname{span}\{1,b\}$ and
\[
V_{j+1}=\operatorname{span}(V_j,AV_j,\{pq:p,q\in V_j\}).
\]
An equality stabilizes the sequence forever, while each strict step increases its dimension. Thus $V_{n-1}$ is stable. A universal finite syntactic list spanning it has source weights at most $W=2^{n-1}$, with unit terms simplified separately. Gram entries cost at most $2W$, multiplication triple moments at most $3W$, and $\langle p,Aq\rangle$ at most $2W$. The Gram nullspace selects a common independent basis, whose nonsingular Gram system recovers multiplication and the generator on this already stable space. Original calibration costs at most order two. This proves the conservative cap. Triple moments alone do not certify closure against competitors of unrestricted size.
\end{proof}

The theorem extends an acquired algebra, not an abstract Hilbert dilation. Two controls make that distinction concrete. On the round sphere, adjoining heat evolutions of powers strictly enlarges $\Kz$ to a heat-invariant reflection quotient. A five-node positive graph still has noninvariant $\Kp$, but the differential direction $A(z^2)$ resolves it. Their exact constructions and a smooth-profile obstruction are in Appendix~\ref{app:controls}. The same five-node structure will support the finite physical inverse in Section~\ref{sec:hidden}.

\section{Invisible geometry and the remaining bridge}\label{sec:invisible}
\subsection{Exact equal-volume fibers}
Let $M=N\times F$ have its product metric and set $b(x,z)=b_N(x)$. For a function independent of $z$, the fiber Laplacian is zero and pointwise squaring remains independent of $z$. The lifted solution of the equation on $N$ therefore solves \eqref{eq:model}; local uniqueness makes it the actual solution. Its output is
\begin{equation}\label{eq:fiber}
y_{N\times F}(t)=\Vol(F)\int_N b_N(x)v(t,x)\,dV_N.
\end{equation}
Consequently equal-volume fibers give identical records for every allowed $f$ and $\mu$, at every forcing order. This is a proved all-controls obstruction.

To make nonisometry and fixed dimension explicit, take $N$ to be a circle of circumference $3$, and choose the flat two-torus fibers with side lengths $(1,1)$ and $(2,1/2)$. Both have area one. The product flat three-tori have shortest noncontractible closed geodesics of lengths $1$ and $1/2$, respectively, so they are not isometric. Any fixed smooth $b_N$ with positive integral gives the identical outputs in \eqref{eq:fiber}. A volume-one product extension also preserves a base system's record if ambient dimension is not fixed. A vanishing compression defect cannot rule out these invisible directions.

\subsection{A finite graph with nonzero leakage}
A finite graph demonstrates why the first feature algebra need not be the final generated algebra. This is a control for a proof mechanism, not a continuum counterexample to an arbitrary-profile quotient theorem. On four vertices use
\begin{equation}\label{eq:graph}
\begin{gathered}
w_{12}=7/10,\quad w_{13}=w_{14}=1,\\
w_{23}=w_{24}=2,\quad w_{34}=2/5,\\
A=\operatorname{diag}(W\one)-W,\quad b=(2,2,3,1).
\end{gathered}
\end{equation}
For $v=(0,0,1,-1)$ one has $Av=(19/5)v$ and $b=2\one+v$. Thus $H_tb=2\one+e^{-19t/5}v$, and $\Pz$ is exactly the three-dimensional algebra of vectors whose first two entries agree. But
\begin{equation}\label{eq:graphleak}
(Ab^2)_1=-2,\qquad (Ab^2)_2=-4.
\end{equation}
Hence $H_tb^2$ leaves $\Kz$ for small $t>0$. In fact its first-minus-second difference is $-2t+O(t^2)$, so, with counting measure,
$\ip{b^2}{D_tb^2}=2t^2+O(t^3)>0$ for sufficiently small $t$. In this finite model $b^2\in\Pz$, unlike the merely limiting use of $b$ in general. Once $Ab^2$ is admitted, the generated algebra separates all four vertices and is the full function algebra. Meanwhile every linear-feature defect test still vanishes.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{leakage_graph.pdf}
\caption{Deterministic finite graph control \eqref{eq:graph}. Every linear heat feature agrees at vertices 1 and 2; the product $b^2$ remains equal there but $Ab^2$ does not. Edge labels are exact positive weights. The graph diagnoses an invalid closure inference, not failure of a continuum uniqueness theorem.}\label{fig:graph}
\end{figure}

\subsection{The remaining arbitrary-profile bridge}
For a noninvariant $\Kz$, the known forms determine the Gram kernel
\begin{equation}\label{eq:Kone}
\ip{H_sp}{H_tq}=B_{s+t}(p,q),\qquad p,q\in\Pz.
\end{equation}
They therefore determine a larger linear heat-generated Hilbert space abstractly. A Hilbert dilation does not determine multiplication among its new elements. In particular the general acquisition of
\begin{equation}\label{eq:missing}
\int_M(H_sp)(H_tq)(H_rw)\,dV,
\qquad p,q,w\in\Pz,
\end{equation}
does not follow from the original $\Pz$ forms alone. The differential acquisition of Section~\ref{sec:differential} supplies additional directions and settles the stated finite-spectral classes, but it does not establish this unrestricted multiplication induction on every smooth manifold. Assuming these three states can be independently prepared would change the experiment. The named five-leaf result in Appendix~\ref{app:five} addresses one attachment ambiguity, not an induction acquiring \eqref{eq:missing} in general. Recovery of the full generated quotient for arbitrary profiles remains open.

\section{Uniform stability fails near a constant port}\label{sec:weak}
Exact response germs distinguish models that can be arbitrarily close as physical bounded-input records. The following estimate extends the near-constant two-node cancellation already present in C145~\cite[visibility and conditioning appendix]{c145}. Its additional scope is a conservative-semigroup estimate uniform over all horizons and positive time-varying loss, with a continuum realization inside the exactly identifiable finite-Fourier class.

Let $b_\epsilon=1+\epsilon\phi$, where $\phi$ is real smooth, $\int\phi=0$, $\|\phi\|_\infty\le1$, and $|\epsilon|\le1/2$. Use a common class of smooth real losses $\mu(t)\ge\mu_*>0$, retaining the original admissible neighborhood when exact-identification comparisons are made. Set $k=|\kappa|$ and
\begin{equation}\label{eq:weakconstants}
\begin{aligned}
0<\rho&\le\mu_*^2/(16k),\quad B_*=2\rho/\mu_*,\\
C_*&=B_*+(2k/\mu_*)B_*^2.
\end{aligned}
\end{equation}
The record distance $d_\rho$ is the supremum of absolute output differences over the same labelled smooth $f$, $\|f\|_\infty\le\rho$, losses and times $t\ge0$ in both systems. Equivalently it uses every finite horizon with a horizon-independent bound. It measures physical $y$, not $e^{M_\mu}y$, arbitrary derivatives, impulses of unbounded height, or inverse-contrast rescalings.

\begin{theorem}[Weak-contrast physical records]\label{thm:weak}
For a closed manifold or a finite connected symmetric graph of volume $V$, let $a'+\mu a+\kappa a^2=f$, $a(0)=0$. The small zero-state physical solution exists globally for the controls above and satisfies
\[
\sup_{f,\mu,t}|y_\epsilon-Va|\le VC_*\epsilon^2.
\]
Two such systems with the same $V,\kappa$ and controls therefore have $d_\rho\le2VC_*\epsilon^2$. There are two fixed equal-volume flat tori, with uniformly positive smooth ports of this form, whose exactly identifiable observable quotient gaps are 1 and 2 for every $\epsilon>0$. Hence no class-uniform modulus tending to zero controls quotient-gap error by $d_\rho$ on this class.
\end{theorem}

The proof and exact quotient construction are in Appendix~\ref{app:weak}. For deterministic additive record error of radius $\eta\ge VC_*\epsilon^2$, the midpoint of the two records is compatible with both. Any estimator then has worst-case gap error at least $1/2$. For every $\eta>0$ a positive $\epsilon$ meets this condition. The midpoint argument is the established deterministic two-point lower bound~\cite[Section 3.6]{weidling}. This is not exact nonidentifiability at positive contrast, pointwise discontinuity at each fixed port, or an assertion about every noise model.

For every fixed $n\ge1$, the same proof's complex forcing extension and multivariate Cauchy give
\[
\|D_f^n(Y_{1,\epsilon}-Y_{2,\epsilon})(0)\|
\le2VC_*\epsilon^2(n/\rho)^n.
\]
The norm uses unit bounded forcing directions and the same loss/time class. Constants grow with $n$; no assertion uniform in order or concerning arbitrary loss/time derivatives follows. The physical controls themselves remain real.

A contrasting conditional calculation uses already acquired linear correlations in the single-exponential torus family. If $a_1=K(t_1)-V$ and $a_2=K(t_2)-V$, then $\lambda=-\log(a_2/a_1)/(t_2-t_1)$. Errors at most $\eta$ with $a_1,a_2>\eta$ give
\begin{equation}\label{eq:logratio}
|\widehat\lambda-\lambda|
\le\frac{\eta}{t_2-t_1}
\left(\frac1{a_1-\eta}+\frac1{a_2-\eta}\right).
\end{equation}
This requires a known baseline and errors in the correlations themselves; it is not stable acquisition from raw nonlinear outputs. Two prescribed samples do not identify a general multimode quotient, even with a positive fixed-contrast margin, as the three-node control in Appendix~\ref{app:weak} shows.

\section{Three physical readings for a calibrated hidden block}\label{sec:hidden}
The preceding exact-data calculus is not a practical measurement prescription. A separate finite-family result does use actual scalar readings, at the cost of complete calibration and very poor sufficient scales. Consider counting measure on five vertices and the original coordinatewise equation~\eqref{eq:model}. Define the orthogonal vectors
\begin{equation}\label{eq:basis5}
\begin{aligned}
e&=(1,1,1,1,1),&x&=(3,3,-2,-2,-2),\\
z&=(0,0,-1,0,1),&r&=(0,0,1,-2,1),\\
d&=(1,-1,0,0,0),&b&=(2,2,1,1,1).
\end{aligned}
\end{equation}
Their squared norms are $5,30,2,6,2$ for $e,x,z,r,d$. For
\begin{equation}\label{eq:theta}
\begin{aligned}
\theta=(\alpha,h,\beta)&\in\Theta
=[4.9,5.1]\times[0.12,0.48]\times[4.9,5.1],\\
\gamma&=\sqrt{h/12}\in[0.1,0.2],
\end{aligned}
\end{equation}
put
\begin{equation}\label{eq:Ahidden}
\begin{aligned}
A_\theta={}&5I-ee^\top+(xz^\top+zx^\top)/10\\
&+\gamma(dr^\top+rd^\top)
 +(\alpha-5)rr^\top/6+(\beta-5)dd^\top/2.
\end{aligned}
\end{equation}
This is a connected positive-weight Laplacian, with all ten weights at least $1/2$. Its port is strictly positive. On $K=\operatorname{span}\{e,x,z\}$ its action is fixed:
\begin{equation}\label{eq:actions5}
\begin{aligned}
Ae&=0,&Ax&=5x+3z,&Az&=5z+x/5,\\
Ar&=\alpha r+6\gamma d,&Ad&=\beta d+2\gamma r,&&
\end{aligned}
\end{equation}
and $b=7e/5+x/5$. Thus the linear port space has dimension three. In the orthonormal hidden basis $r/\sqrt6,d/\sqrt2$, the block is
\begin{equation}\label{eq:Hhidden}
H_\theta=\begin{pmatrix}\alpha&\sqrt h\\\sqrt h&\beta\end{pmatrix}.
\end{equation}
The nonsymmetric coordinate matrix in the unnormalized basis $r,d$ is instead $\left(\begin{smallmatrix}\alpha&2\gamma\\6\gamma&\beta\end{smallmatrix}\right)$. These conventions are not interchangeable. Subscript $2$ in hidden-semigroup estimates denotes the Euclidean operator norm in the orthonormal coordinates. The induced infinity norms in Appendix~\ref{app:design} apply to its displayed matrices. The nonsymmetric coordinate action is not substituted into the orthonormal estimates.

\begin{proposition}[Hidden at the first two orders]\label{prop:H12}
The complete first and mixed second forcing responses at zero forcing agree throughout $\Theta$, for every admitted scalar loss history and observation time. The full generated nonlinear quotient is nonetheless $\R^5$, and distinct parameters give distinct unmarked weighted-graph isomorphism classes. Their common unweighted support is $K_5$.
\end{proposition}
\begin{proof}
Every linear state $v_p(t)=\int_0^tE_\theta(t,s)bp(s)\,ds$ and backward receiver $E_\theta(T,t)b$ lie in $K$ and are independent of $\theta$, where $E_\theta=e^{-\int\mu}e^{-(t-s)A_\theta}$. Therefore
\[
D_f^2y_\theta(0)[p_1,p_2]
=-2\kappa\int_0^T\langle E_\theta(T,t)b,v_{p_1}(t)v_{p_2}(t)\rangle\,dt
\]
is also independent of $\theta$. This is equality at zero forcing, not about driven backgrounds. Further derivatives of these identical loss-dependent maps agree whenever defined.

The identities
\[
z=(125A^2b-640Ab)/366,\quad
z^2=2e/5-2x/15+r/3
\]
and $(Az^2)_1-(Az^2)_2=4\gamma$ show that $(b,z,Az^2)$ separates the vertices. Finite interpolation supplies the full function algebra. This is structural generation, not separate physical actuation. The exact edge and unmarked-isomorphism proof is in Appendix~\ref{app:hiddenrealization}.
\end{proof}

Fix a known constant $\mu>0$ in the admissible neighborhood. In the positive inverse below the entire family, port, $\kappa\ne0$, loss, waveform, amplitude, timings and output scale are known. Only $\theta$ is unknown. For $f=aq$ write ordinary coefficients $y=\sum a^ny_n$; the repeated third forcing derivative is $6y_3$. Put
\begin{equation}\label{eq:cubickernel}
\begin{aligned}
\omega&=\sqrt{3/5},\qquad
 g(t)=-\frac3{5\omega}e^{-(\mu+5)t}\sinh(\omega t),\\
v_q&=g*q,\\
C_{\theta,q}(t)&=\frac43\int_0^t g(t-u)v_q(u)
 \int_0^u e^{-\mu(u-s)}v_q(s)^2\\
&\hspace{5.5em}\cdot[e^{-(u-s)H_\theta}]_{11}\,ds\,du.
\end{aligned}
\end{equation}
The parameter-dependent cubic output is $\kappa^2C_{\theta,q}$. Hidden return moments are
\begin{equation}\label{eq:moments3}
M_1=\alpha,\quad M_2=\alpha^2+h,\quad
M_3=\alpha^3+(2\alpha+\beta)h.
\end{equation}
Their classical Jacobi inverse~\cite{deboor} is
\[
\alpha=M_1,\quad h=M_2-M_1^2,\quad
\beta=\frac{M_3-2M_1M_2+M_1^3}{M_2-M_1^2}.
\]
The substantive bridge is not this algebra but the uniform passage from its moments to actual readings.

\begin{theorem}[A global three-reading inverse]\label{thm:three}
For the calibrated family~\eqref{eq:Ahidden}, choose $T,\varepsilon,\delta>0$ by the explicit restrictions in Appendix~\ref{app:design}. They specify one fixed nonnegative $q\in C_c^\infty((0,4T))$, $0\le q\le1$, equal to one on $[\varepsilon,3T]$. The physical map
\[
F_\delta(\theta)=(y_\theta(\delta q;T),y_\theta(\delta q;2T),y_\theta(\delta q;3T))
\]
is globally injective on $\Theta$, with
\begin{equation}\label{eq:rawlower}
\|F_\delta(\theta)-F_\delta(\theta')\|_\infty
\ge\frac{\kappa^2\delta^3}{2L_MN_0}\|\theta-\theta'\|_\infty,
\end{equation}
where $L_M=25135/12$ and the finite explicit $N_0$ is defined there. The three samples may be taken non-destructively along one trajectory; destructive terminal measurements require three repeated runs. No exact derivative, extra source or separately prepared internal state is measured.
\end{theorem}

The proof keeps uniform parameter-derivative bounds through cubic time truncation, smooth pulse modification and all higher amplitude orders. A local Jacobian argument or an output-only remainder would not establish this global result. It uses the convexity of $\Theta$, not of its generally nonconvex data image.

For a continuous forward approximation with uniform error $\varepsilon_f$, observed data error $\eta$, and a returned $\widehat\theta\in\Theta$ whose infinity-norm residual is within $\varepsilon_{\rm opt}$ of the global infimum, the conditional consequence is
\begin{equation}\label{eq:error3}
\|\widehat\theta-\theta\|_\infty
\le\min\left\{\frac9{25},
\frac{2L_MN_0}{\kappa^2\delta^3}(2\eta+2\varepsilon_f+\varepsilon_{\rm opt})\right\}.
\end{equation}
A certified forward solver and optimizer are hypotheses, not implemented outputs. Timing, port, loss, waveform and other calibration errors require their own justified forward-error bounds.

\paragraph{Practical scale.}
The retained high-precision evaluation of these sufficient restrictions at $\mu=\kappa=1$ gives $T\simeq5.4043\times10^{-25}$, $\log_{10}N_0\simeq300.36$ and $\delta\simeq1.6493\times10^{-314}$. This is a logarithmic arbitrary-precision scale calculation, not a computation of physical sample outputs. It demonstrates neither useful noise tolerance nor feasibility. The bounds are conservative existential conditions, not optimal lower limits, and the model includes no hardware bandwidth, timing or amplitude floor.

\begin{corollary}[An isospectral curve]\label{cor:isospectral}
The curve $\alpha=5+s$, $\beta=5-s$, $h=27/100-s^2$, $|s|\le1/10$, lies in $\Theta$ and has fixed full graph spectrum and identical complete zero-forcing first and second responses. Its members are nonisomorphic weighted graphs. For every fixed bounded nonnegative smooth pulse active before observation, its ordinary cubic coefficient is affine and strictly decreasing in $s$. A sufficiently small fixed positive amplitude gives a one-reading conditional inverse along this known curve.
\end{corollary}
Its hidden return kernel is
\[
e^{-5t}\left(\cosh(\nu t)-\frac{s}{\nu}\sinh(\nu t)\right),\qquad
\nu=\sqrt{27/100}.
\]
The varying quantities are return weights $1/2\mp s/(2\nu)$, not eigenvalues. The proof and the separate one-parameter coupling result are in Appendix~\ref{app:curves}. Nonlinear isospectral discrimination, higher-kernel information, Jacobi/Prony inversion and finite analytic experimental identification are established~\cite{c145,karachalios,deboor,prony,sontag}. The retained claim is this constrained graph realization and its explicit global physical-sample bridge, not a universal sufficiency theorem for third response.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{hidden_return.pdf}
\caption{Analytic auxiliary return kernels along the isospectral curve, after removing the common factor $e^{-5t}$. Eigenvalues are fixed while return weights change. This plot is not a physical small-amplitude output, numerical inverse, or noise-performance experiment.}\label{fig:return}
\end{figure}

\section{Positioning, verification and remaining limits}\label{sec:limits}
\subsection{What the information assumptions buy}
The ideal acquisition results use all finite forcing orders, polynomial continuation outside the physical loss neighborhood, narrow-pulse limits, long root waits and positive-time analytic continuation. Differential sources add right gap derivatives with a finite but expression-dependent Sobolev budget. The calibrated uniform $\kappa u^2$ and fixed $A,b,\kappa$ while loss varies are essential. An unknown spatial reaction coefficient is a different inverse problem. The finite-graph order cap bounds forcing degree, not the number of experiments or the conditioning of these operations.

The finite-family result has a different information contract: an entire known model class and exact input/output calibration replace unrestricted identification. It measures three actual scalar values, but its sufficient time and amplitude scales are existential. Neither this theorem nor exact quotient identification supplies useful raw-data noise tolerance, a hardware protocol, an implemented certified solver or an unknown-calibration inverse. The weak-contrast theorem is compatible with both: it rules out a uniform gap modulus over a larger class with vanishing nonconstant contrast, not every fixed-family inverse.

\subsection{Closest established mechanisms}
The unpublished portfolio manuscript C145~\cite{c145} uses first and mixed-second temporal jets on one horizon at known fixed loss. Both its source and competitors are cyclic. Its universal result through five vertices therefore does not conflict with our noncyclic five-node family. Its arbitrary-size spectral-band and joint quadratic-Krylov regimes are also separate hypotheses. Reaction-sign and port-normalization conventions are not the substantive distinction. C145's all-order hidden-graph ambiguity has a multiplication-invariant reachable algebra; here $K$ is not multiplication invariant and cubic interactions return hidden information. C145 also supplies the earlier isospectral four-node distinction at second order, the near-constant cancellation mechanism, and fixed-calibration ideal-transfer stability. We neither originate those mechanisms nor strengthen that tensor estimate under errors in calibration or kernel acquisition.

Karachalios et al.~\cite[Sections 2.5.1--2.5.3, Remark 2.1 and Section 4]{karachalios} use third kernels to constrain a second-kernel nullspace after identifying a minimal linear model, and explicitly discuss differing linear and nonlinear minimal dimensions. This is a direct predecessor for higher-order discrimination. It does not supply our variable hidden physical Laplacian block with fixed coordinatewise squaring and the uniform finite-amplitude sample estimate. Nonlinear reachability beyond linear Krylov space and tree/Volterra expansions are established~\cite{bennergoyal,redmann}.

The two-by-two moment inverse is classical Jacobi reconstruction~\cite[Section 2, equations (3)--(5)]{deboor}. Prony theory already counts three unknown moments or values for a normalized two-atom exponential measure~\cite[Sections 1.1 and 2]{prony}. Our physical samples are neither hidden-return samples nor exact cubic coefficients. The bridge in Appendix~\ref{app:design} controls parameter derivatives through that distinction. Sontag's generic analytic experimental identification and local parameter-count results are also prior~\cite[Theorems 1--2, Proposition 2.2 and Lemma 2.3]{sontag}; the present particular global box design is not a universal improvement over those experiment counts. Linear graph isospectral ambiguity itself has direct precedents~\cite[Figure 1 and Appendix A]{blasten}.

Separable temporal-spatial excitation is not new in nonlinear parabolic inverse problems. Choy et al.~\cite[Theorems 2.1--2.2]{choy} treat a known background and domain with separable Dirichlet excitation, observe space-time conormal flux on an open boundary subset, and recover a reaction law. Their equality-or-infinite-sign-change alternative and finite-sign-change stability priors are different from unknown-generator recovery with a fixed collocated scalar readout. Their stability guarantees are not imported here.

The wave problem in the unpublished portfolio reports~\cite{d50} uses a cyclic port and a separating multiplier $\gamma b^2$. Its finite-block certificate requires a minimum port weight for every low mode, together with gap, mass and regularity priors on bounded-error transformed data. Our two-dimensional zero-linear-weight hidden block deliberately violates that visibility premise. Its reported finite-block percentage concerns transformed-error assumptions, not a raw finite-time geometry guarantee, and its abstract spectral-tail ambiguity is not equality of full nonlinear manifold data. No subsumption in either direction is claimed; this comparison is limited to the supplied report passages recorded in the evidence map.

The geometric reconstruction, compression defect and invariant quotient endpoints remain established~\cite{schildkraut,tian,graphons}. The finite acquisition argument, its stated class extensions and the constrained physical-sample bridge are the bounded claims after those ingredients are credited. The comparison with older infinite-dimensional realization and heat-time-coloured, profile-decorated tree equivalence remains incomplete. Unavailable original IEICE and Sussmann passages are unresolved priority work, not evidence of absence. No exhaustive priority clearance or external human peer review is claimed.

\subsection{Scoped formal and computational evidence}\label{sec:formal}
Eight Lean modules contain 61 accepted named declarations, including two coordinate extensionality helpers. They cover explicit weighted-Laplacian energy and edge bounds; finite basis actions and product projections; hidden return moment and polynomial identities; the isospectral parameter substitution; exact finite matrix inverses and row-sum calculations; conditional perturbation-budget algebra; and residual-error/diameter composition. The count is not 61 scientific theorems or a percentage of the manuscript formalized.

The source map states the exclusions precisely. It does not formalize PDE or ODE evolution, state positivity, semigroup invariance, complete first/second response equality, physical source acquisition, Sobolev limits, geometric/quotient rigidity, the derivation of cubic coefficients from dynamics, analytic time/amplitude estimates, or the complete three-reading theorem. The conditional error modules assume their analytic bounds. The inverse row-sum declaration is an explicit maximum, not a formally defined induced matrix norm. The coordinate hidden matrix is in the unnormalized $r,d$ basis.

The accepted sources passed a fresh local cold source replay on pinned Lean 4.35.0 and Mathlib, using the official compiled dependency cache. All 61 dependency reports contain only the standard axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}; five deliberately false controls failed at false mathematical goals. These are engineering checks of this finite scope, not clean-machine dependency compilation or verification of the analytic exclusions. Failed development attempts and exact per-run identities are retained.

The cumulative exact suites, coefficient controls and schematic/analytic figures are supporting evidence. The saved scale illustration is logarithmic arbitrary precision, not a tiny-amplitude forward experiment or an empirical coverage study. No new scientific simulation or numerical analytic continuation is supplied by this consolidation. Public deposition, independent clean-machine reproduction, broader prior-art resolution and any useful physical design remain further work.

\paragraph{Companion materials and availability.}
The companion materials supplied with this review draft~\cite{companion} contain the exact editable files in \texttt{manuscript/}, the accepted finite-algebra sources and replay evidence in \texttt{verification/}, and the current manuscript/input pins in \nolinkurl{SOURCE_PINS.json}. The cumulative map is \nolinkurl{SOURCE_CLAIM_EVIDENCE_MAP.md}; the formal exclusions are in \nolinkurl{verification/SOURCE_CLAIM_MAP.md}. The complete C145 v0.4 source is supplied at \nolinkurl{evidence/references/C145_v0_4_ultrax2_passB/manuscript/c145_manuscript.tex}. C145 and D50 are unpublished portfolio comparisons, not public literature. The D50 comparison remains limited to the supplied passages identified in the map; its complete source is not reproduced here. No public supplement DOI or stable public archive is available. Accessible deposition of the exact manuscript, evidence and distributable comparison sources remains a prerequisite for external submission; provision in this review bundle does not establish public referee access.

\appendix
\section{A constant-loss acquisition result}\label{app:resolvent}
\begin{proposition}[Simple spectrum and visible overlaps]\label{prop:simple}
Within the class of systems having simple Laplace spectrum and nonzero overlap of $b$ with every normalized eigenfunction, $\Dc$ determines $(M,g,b)$ up to an isometry transporting $b$. Both comparison systems are required to lie in that class.
\end{proposition}
\begin{proof}
Write $R(z)=(A+z)^{-1}$. The first response determines
\[
G(z)=\ip b{R(z)b}=\sum_i\frac{b_i^2}{z+\lambda_i},
\]
initially on positive real arguments and then by exact analytic continuation. Its poles and residues determine the simple spectrum and $|b_i|$. Choose real eigenfunction signs so that $b_i>0$. The zero eigenfunction is then the positive normalized constant.

For constant loss $\mu$, use two exponential temporal inputs of positive rates $s,t$, switched on at time $-T$ and observed at zero; translate the interval to a positive-time experiment. Let $T\to\infty$ \emph{after} taking mixed forcing derivatives. Decay in the past and Duhamel's formula give
\begin{equation}\label{eq:volterra}
\begin{aligned}
K_\mu(s,t)&=-2\kappa F(\mu+s,\mu+t,\mu+s+t),\\
F(x,y,z)&=\int_M(R(x)b)(R(y)b)(R(z)b)\,dV.
\end{aligned}
\end{equation}
The factor two belongs to the mixed derivative. The parameter map $(\mu,s,t)\mapsto(x,y,z)$ has determinant $-1$ and inverse
\[
\mu=x+y-z,\qquad s=z-y,\qquad t=z-x.
\]
An open loss interval therefore supplies $F$ on an open three-dimensional set. Analytic uniqueness determines it throughout the positive domain and its meromorphic continuation. Smoothness of $b$ makes $R(z)b$ a smooth-function-valued meromorphic map, so multiplication and independent residues are legitimate without an uncontrolled triple eigenfunction sum. At simple eigenvalues,
\begin{equation}\label{eq:residues}
\begin{aligned}
&\Res_{x=-\lambda_i}\Res_{y=-\lambda_j}\Res_{z=-\lambda_k}F\\
&\hspace{3em}=b_ib_jb_k\int_M\phi_i\phi_j\phi_k\,dV.
\end{aligned}
\end{equation}
Divide by the nonzero overlaps. The constant coefficient fixes the unit and volume. The recovered multiplication, spectrum, and profile identify the smooth algebra and metric by the standard argument in Section~\ref{sec:reconstruction}; see also Ref.~\cite{schildkraut}.
\end{proof}

At a repeated eigenvalue, a resolvent residue gives only the projection of $b$ into that eigenspace. Formula~\eqref{eq:residues} cannot be divided to manufacture the missing basis vectors. This is why the main theorem uses feature polynomials instead.

\subsection{The fixed-loss tensor kernel and C145}
For four distinct formal poles $\lambda_i$ and $D(x)=\prod_{i=1}^4(x+\lambda_i)$, the symmetric rational function
\begin{equation}\label{eq:null}
\begin{aligned}
F_{\rm null}(x,y,z)&=\frac{N_\mu(x,y,z)}{D(x)D(y)D(z)},\\
N_\mu(x,y,z)&=(x+y-z-\mu)(x+z-y-\mu)\\
&\hspace{3em}\cdot(y+z-x-\mu).
\end{aligned}
\end{equation}
vanishes on the fixed-loss measurement plane. Its partial fractions define a formal symmetric trilinear tensor. They have not been shown to be the difference of two physical manifold or graph multiplication tensors.

The C145 manuscript~\cite[Section~4, complete symmetric nullspace proposition]{c145} gives the numerator factor
\[
\Xi(s,t,w)=(s+t-w)(s+w-t)(t+w-s).
\]
Under $x=s+\mu$, $y=t+\mu$, and $z=w+\mu$, it becomes exactly the numerator in \eqref{eq:null}. The four-pole example is the constant-residual-polynomial case of that symmetric-plane mechanism. C145 supplies a complete finite-dimensional nullspace after its ground-slice calibration, and uses physical multiplication constraints to exclude null tensors as actual graph differences in its stated regimes. Its results include cyclic sources with at most five vertices, rooted sources through six, and arbitrary-size sufficient separation conditions, with cyclicity imposed on both systems. It is a separate completed internal manuscript, not evidence here of a public publication date.

Accordingly, \eqref{eq:null} does not prove that variable loss is necessary for geometric identification. It proves a limitation of recovering an \emph{unrestricted formal tensor} from the fixed slice. Variable loss is sufficient to obtain independent resolvent arguments in Proposition~\ref{prop:simple}; fixed-loss physical uniqueness may still hold.

\section{The named five-leaf attachment pair}\label{app:five}
This appendix retains one supplementary acquisition statement. It is not used in the proof of Theorem~\ref{thm:acquisition}. Let $\beta$ denote the spatial profile to avoid confusion with the reaction-time label $b$. Write
\[
P_{12}=(H_{a-t_1}\beta)(H_{a-t_2}\beta),\quad
P_{34}=(H_{b-t_3}\beta)(H_{b-t_4}\beta).
\]
There are five individually labelled source pulses and four individually labelled directions in the \emph{same scalar} virtual reaction profile, at $a,b,c,d$. In the chamber
\begin{equation}\label{eq:originalchamber}
t_1,t_2<a<t_3,t_4<b<t_5<c<d<T,
\end{equation}
the named targets, before the common mixed-derivative factor $(-2)^4=16$, are
\begin{equation}\label{eq:A5}
\begin{aligned}
A_5={}&\ip\beta{H_{T-d}\{H_{d-c}S_{125}\cdot H_{d-b}P_{34}\}},\\
S_{125}={}&(H_{c-a}P_{12})(H_{c-t_5}\beta),
\end{aligned}
\end{equation}
and
\begin{equation}\label{eq:B5}
\begin{aligned}
B_5={}&\ip\beta{H_{T-d}\{H_{d-c}S_{345}\cdot H_{d-a}P_{12}\}},\\
S_{345}={}&(H_{c-b}P_{34})(H_{c-t_5}\beta).
\end{aligned}
\end{equation}
All source and reaction labels occur once in the selected mixed coefficient, so each binary insertion contributes the factor $-2$ from the square. Lemmas~\ref{lem:virtual}--\ref{lem:pulse} justify these labelled limiting coefficients from the physical data.

\begin{proposition}[The specified attachment pair]\label{prop:five}
The data $\Dt$ determine $A_5$ and $B_5$ separately throughout \eqref{eq:originalchamber}.
\end{proposition}
\begin{proof}
For $A_5$, first use the crossed chamber
\begin{equation}\label{eq:crosschamber}
t_1,t_2<a<t_5<c<t_3,t_4<b<d<T.
\end{equation}
At $a$, only leaves 1 and 2 are present, and its insertion must form their pair. At $c$, only that pair and leaf 5 can use all the labels so far, forcing $S_{125}$. Before $b$ the available subtrees are exactly $S_{125}$, leaf 3, and leaf 4. There are three choices for the next binary combination: combine leaves 3 and 4, combine $S_{125}$ with leaf 3, or combine $S_{125}$ with leaf 4. The final insertion at $d$ joins the remaining two factors. Thus the measured coefficient is exactly $16(A_5+S_3+S_4)$, where
\begin{equation}\label{eq:nuisance}
\begin{aligned}
S_3&=\ip\beta{H_{T-d}\{H_{d-b}Q_3\cdot H_{d-t_4}\beta\}},\\
Q_3&=(H_{b-c}S_{125})(H_{b-t_3}\beta),\\
S_4&=\ip\beta{H_{T-d}\{H_{d-b}Q_4\cdot H_{d-t_3}\beta\}},\\
Q_4&=(H_{b-c}S_{125})(H_{b-t_4}\beta).
\end{aligned}
\end{equation}
Delay $t_4$ into $(b,d)$; only $S_3$ remains. The individual function $S_3$ is analytic in $t_4$ for $t_4<d$ with all other edges positive. Its values on the delayed interval determine its values back in $(c,b)$. Delaying $t_3$ analogously isolates $S_4$. Subtraction determines $A_5$ in the crossed chamber.

Each positive heat edge depends analytically on its length in smooth Sobolev topologies; multiplication is continuous at sufficiently high order. Thus the scalar target $A_5$ is real analytic on its own positive-edge domain
\begin{equation}\label{eq:targetdomain}
\begin{gathered}
t_1,t_2<a<c<d<T,\qquad t_5<c,\\
t_3,t_4<b<d,
\end{gathered}
\end{equation}
intersected with positive source times. This is an open convex domain, containing both \eqref{eq:originalchamber} and \eqref{eq:crosschamber}. There is no edge between the labels $b$ and $c$ in $A_5$, so they may cross without negative heat time. Analytic uniqueness continues the \emph{isolated target}, not the entire measured sum whose history content changes between chambers. The symmetric exchange of the pairs $12,34$ and labels $a,b$ gives $B_5$, with isolation chamber
$t_3,t_4<b<t_5<c<t_1,t_2<a<d<T$.
\end{proof}

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{five_leaf_pair.pdf}
\caption{The two named five-leaf attachments. Internal labels show where each pair is combined with leaf 5. In the left target there is no edge between $b$ and $c$; in the right there is no edge between $a$ and $c$. These missing edges permit the respective crossed isolation chambers. The diagram is not an all-orders separation argument.}\label{fig:five}
\end{figure}

The proposition does not treat every five-leaf labelling or provide an induction for arbitrary trees. The saved forward checks evaluate its coefficient identities at specified times; they do not reconstruct an analytic continuation from noisy measurements. The general multiplication-acquisition problem \eqref{eq:missing} remains open.

\section{Finite words and right heat-gap derivatives}\label{app:differential}
\subsection{Coalesced coefficient words}
For a locally analytic scalar functional $\Phi$ on a Sobolev algebra $H^s$, $s>\dim M/2$, define $D_p\Phi(u)=D\Phi(u)[p]$ and $L_Q\Phi(u)=D\Phi(u)[-u^2]$. The chain rule gives
\[
[D_q,L_Q]\Phi(u)=D\Phi(u)[-2uq],
\]
and another constant-direction derivative gives the first identity in~\eqref{eq:brackets}. The Hessian terms cancel by symmetry. In particular, with $W_1=D_b$ and
\[
W_j=-\tfrac12[W_{j-1},[D_b,L_Q]],
\]
induction gives $W_j=D_{b^j}$. Each monomial has $j$ source letters and $j-1$ reaction letters.

\begin{lemma}[Coalesced finite-word access]\label{lem:word}
Fix a finite ordered word of translations $S_a(u)=u+ab$, reactions $R_\theta(u)=u/(1+\theta u)$, and forward heat maps. At each fixed original forcing degree $N$, the scalar coefficients of the word, evaluated from zero and ending at $\langle b,u\rangle$, are determined by the original data, including reaction-area derivatives and zero waits between successive letters.
\end{lemma}
\begin{proof}
At positive pulse widths, give each source pulse its own amplitude and each reaction pulse its own area; use disjoint ordered temporal supports. The loss-continuation lemma determines the fixed-degree forcing coefficient as a polynomial of reaction degree at most $N-1$. The pre-source reaction baseline acts on zero and the final taper is after observation. Those parts do not affect the coefficient.

Fix $N$ before narrowing intervals. The triangular source-jet recursion, the Sobolev product bound and the bounded $L^1$ masses of the fixed pulse shapes control its finitely many coefficients. The proof of Lemma~\ref{lem:pulse} applies successively through the finite word, also when the intervening waits tend to zero. This uses strong continuity on convergent coefficient vectors and the compact image of each limiting continuous path, not operator-norm convergence of heat to the identity. The decomposition
\[
H_\epsilon z_\epsilon-z
=H_\epsilon(z_\epsilon-z)+(H_\epsilon z-z)
\]
justifies each passage. There are only finitely many such replacements.

The area-polynomial degree is bounded independently of width. Values on a fixed finite unisolvent interpolation grid of bounded areas converge, so every area coefficient converges through a fixed finite matrix. This legitimizes reaction differentiation after the pulse limit without claiming convergence of whole nonlinear response maps. With pullbacks $F^*\Phi=\Phi\circ F$, operator products occur chronologically from left to right and act on the final functional from the right. Their mixed derivatives are the required words. Different commutator terms are distinct scalar protocols combined after observation.
\end{proof}

A functional identity is inserted between actual upstream and downstream protocols and then differentiated in their source amplitudes. It is not an oracle for its value at a freely prepared state. In particular a bracket cancels interactions with the incoming state; simply generating $b^2$ once from zero would not give that substitution rule.

For virtual source multiplicities $r_j$ with power labels $n_j$, let $R=\sum r_j$ and $N=\sum n_jr_j$. Replacing their derivatives by products of $W_{n_j}$ uses $N$ original source letters and $N-R$ internal reaction letters. At zero initial state with linear observation, the degree-$R$ virtual response is homogeneous of external reaction degree $R-1$. Extract that degree by first scaling the entire prescribed external profile by $\lambda$, differentiating at $\lambda=0$, and finally evaluating the known polynomial at one. The total reaction degree is $N-1$. This step matters: a degree-two burst coefficient can be nonzero at unit reaction area with zero reaction differentiations, so counting derivatives at a nonzero baseline is not the same statement.

All linear combinations are expanded into finitely many homogeneous terms. At a fixed virtual order, smooth temporal sources multiplying finitely many generated directions can also be obtained by coefficientwise quadrature of their finite Duhamel integrals. The number of temporal locations may grow while the required forcing order stays fixed. This is not finite sampled-data acquisition.

\subsection{The finite Sobolev scale}
Let $T_h^*\Phi(u)=\Phi(H_hu)$, $h\ge0$. Its right generator is $L\Phi=D\Phi[-Au]$ on smooth states. Direct differentiation yields
\[
D_pL\Phi=D^2\Phi[p,-Au]+D\Phi[-Ap],
\]
whereas $LD_p\Phi=D^2\Phi[-Au,p]$. Subtraction proves the second identity in~\eqref{eq:brackets}. Equivalently compare source-then-heat and heat-then-source and subtract their mixed scalar derivatives. No backward heat operation occurs.

\begin{lemma}[Finite mixed-gap regularity]\label{lem:gaps}
Fully expand one finite recursive source word. Fix its source degree, reaction derivatives and total heat-gap derivative order $K$. After taking the pulse limits at fixed positive gaps, its coefficient map has continuous mixed right derivatives through order $K$ at the boundary of the nonnegative gap orthant into $H^s$, provided the entering smooth finite jets are taken in $H^{s+2K}$. The derivatives replace heat factors by powers of $-A$ and apply the finite product rule.
\end{lemma}
\begin{proof}
In spectral Sobolev norms, for $j\le K$,
\[
\partial_h^jH_hz=(-A)^jH_hz,\qquad
\|A^jH_hz\|_{H^r}\le\|z\|_{H^{r+2j}}.
\]
Strong continuity on the domain includes $h=0$ as a right limit. Induct in the finite triangular jet recursion, using the scale $H^{s+2(K-j)}$ after $j$ derivatives. Every remaining space is a multiplication algebra. Expanding first ensures that the number of source letters, products, gaps and derivative losses is finite, even for recursively generated directions. Smooth $b$ supplies each finite regularity budget.
\end{proof}

Our order of limits is pulse coalescence at fixed positive gaps first, then right gap derivatives of the exact resulting coefficient function. No derivative is taken through an unestimated pulse-limit error. Pointwise pulse convergence alone would not justify that interchange. There is no fixed-$H^s$ bounded-vector-field assertion for $-A$, nor a uniform bound over all words.

For a pure expression $p$, define recursively
\[
\begin{aligned}
W_b&=D_b,\qquad W_{Ap}=-[W_p,L],\\
W_{pq}&=-\tfrac12[W_p,[W_q,L_Q]].
\end{aligned}
\]
Induction proves $W_p=D_p$ and the stated source, reaction and generator counts. Heat derivatives add no forcing or reaction degree. Lemmas~\ref{lem:word} and~\ref{lem:gaps} thus establish all the finite virtual source jets used in Theorem~\ref{thm:differential}.

\paragraph{A finite insertion with an earlier source.}
Write $D=D_b$, $Q=L_Q$, and
\[
P=D^2Q-2DQD+QD^2.
\]
Then the fully expanded words are
\[
\begin{aligned}
D_{b^2}&=-\tfrac12P,\\
D_{A(b^2)}&=\tfrac12\bigl(D^2QL-2DQDL+QD^2L\\
&\hspace{3.5em}-LD^2Q+2LDQD-LQD^2\bigr).
\end{aligned}
\]
The first word has two original source letters and one internal reaction letter. The second has the same counts and one right heat-gap derivative.

For a concrete insertion, let an earlier original pulse followed by a fixed heat wait supply the incoming jet $\eta H_tb$, with $t>0$. It is generated by that pulse, not independently prepared. Take the downstream finite-jet functional
\[
\Phi_\lambda(u)=\langle b,H_\ell R_\lambda(H_\tau u)\rangle,
\qquad \ell,\tau>0.
\]
For either $p=b^2$ or $p=A(b^2)$, the coefficient of $\eta\lambda$ in $(D_p\Phi_\lambda)(\eta H_tb)$ is
\[
-2\langle b,H_\ell[(H_{\tau+t}b)(H_\tau p)]\rangle.
\]
Expand $D_p$ into the displayed words inside this downstream functional. Every term is a separate scalar protocol, combined after observation. There are $R=2$ virtual source occurrences with total original weight $N=3$: one earlier $b$ and one weight-two insertion. Extracting the external reaction degree $R-1=1$ at $\lambda=0$ adds one reaction letter to the internal one, giving $N-1=2$. The $A(b^2)$ example additionally uses gap order $K=1$ and the finite Sobolev budget $H^{s+2}$. Pulse limits are taken before that right derivative. This expands the existing identities; it neither supplies a new actuator nor asserts a finite-amplitude reaction experiment.

\subsection{From source jets to measured algebras}
The one- and two-interval selections of Section~\ref{sec:acquisition} now use incoming features $H_tp$, $p\in\Db$. For example the two-burst selection is still
\[
(m+1)(-1)^{n+m-1}W^mH_\tau(X^n),
\]
with exactly one earlier factor; weighted source substitution preserves its degree budget. The receiver is still $b$, so the same long-time mean and order-two calibration determine the absolute normalization. Positive-time analytic continuation removes the late-age condition, not by negative heat propagation.

For countability, let $\mathcal G$ be the pure finite expressions obtained from $b$ by $A$ and binary multiplication, with no arbitrary real constants inserted into the grammar. It is countable and $\Db=\operatorname{span}_{\R}\mathcal G$. Features $H_rg$, $g\in\mathcal G$, rational $r>0$, generate the same completed sigma-algebra and $L^2$ closure as all features, by linearity and smooth heat continuity. Each finite tuple has compact range. Its moments determine its pushforward measure, giving the common measured algebra exactly as in Section~\ref{sec:reconstruction}. Multiplication is preserved on bounded functions, not asserted for arbitrary pairs of $L^2$ elements. The full-feature and conditional heat-invariant conclusions therefore follow with the same two-system hypotheses. For smooth invariant closures the two-inclusion heat-smoothing proof also gives $\Ab=C^\infty\cap\Kd$.

\section{Enlargements and closure boundaries}\label{app:controls}
\subsection{A reflection quotient on the sphere}
On the unit sphere put
\[
f=x^2+2y^2-3z^2,\quad
g=x^2+4y^2+9z^2-14/3,\quad b=c+f,
\]
with $c>3$. Both $f$ and $g$ are degree-two harmonics. From
\[
Af=6f,\quad Ag=6g,\quad
|\nabla f|^2=4(g+14/3-f^2)
\]
we obtain $A(f^2)=20f^2-8g-112/3$. The mean of $f^2$ is $28/15$, its degree-two component is $4g/7$, and the residual has eigenvalue 20. Consequently
\begin{equation}\label{eq:spherepower}
\begin{aligned}
H_tb^2={}&c^2+28/15+e^{-6t}(2cf+4g/7)\\
&+e^{-20t}(f^2-4g/7-28/15).
\end{aligned}
\end{equation}
The initial algebra is $\R[f]$. At any positive time the coefficient of $g$ in~\eqref{eq:spherepower} is nonzero, so $\Pp$ contains $g$. The invertible system with rows $(1,1,1),(1,2,-3),(1,4,9)$ recovers $x^2,y^2,z^2$. Their polynomials are dense on the coordinate-sign-reflection quotient. Conversely every generator is reflection invariant because heat commutes with these isometries. Hence $\Kp=L^2(S^2)^G$, a heat-invariant proper subspace.

Strictness is an almost-everywhere statement. The squared coordinates have positive density on the interior of their two-dimensional simplex; $(f,g)$ are independent affine coordinates there. Their joint law has positive planar density, so it cannot be supported on a measurable graph $g=G(f)$, whose planar measure is zero by Fubini. Thus $g\notin L^2(\sigma(f))=\Kz$. This recovers a measured quotient, not the entire sphere or a claimed closed smooth quotient manifold.

\subsection{Four-node improvement and five-node obstruction}
For the four-node graph in~\eqref{eq:graph}, the original features cannot split vertices 1 and 2, whereas
\[
(H_tb^2)_1-(H_tb^2)_2
=-\frac{10}{\sqrt{66}}e^{-26t/5}\sinh(\sqrt{66}t/5)
\]
is nonzero for every $t>0$. Together with $b$, it separates all four vertices. This improvement still does not force $\Kp$ to be invariant in general.

For the vectors $e,x,z,r,d$ defined in Section~\ref{sec:hidden}, take
\[
A_0=5I-ee^\top+(xz^\top+zx^\top+dr^\top+rd^\top)/10
\]
and $b_0=(1,1,0,0,0)$. It is a positive-weight Laplacian. The heat features span $\operatorname{span}\{e,x,z\}$, whose polynomial algebra is $E=\{u:u_1=u_2\}$. Since $b_0^j=b_0$, $\Pp=\Pz=E$, but
\[
(A_0z^2)_1-(A_0z^2)_2=2/5.
\]
Replacing $b_0$ by $1+b_0$ makes the port strictly positive and leaves the conclusion unchanged, since every power is affine in $b_0$.

Differential acquisition resolves this example:
\[
z=(125A_0^2b_0-640A_0b_0)/366.
\]
Then $z^2$ and $A_0z^2$ are available expressions, and $(b_0,z,A_0z^2)$ separates all five vertices. This is a finite mechanism countercontrol and its resolution, not a smooth-manifold counterexample to every quotient conjecture.

\subsection{Why arbitrary smooth profiles remain open}
On a circle let a nonzero nonnegative smooth bump $b$ have support in a proper closed arc. Local differentiation and multiplication preserve support there; the unital differential algebra and its smooth closure are constant on the complementary open arc. Positive heat evolution of $b$ is analytic and nonconstant and cannot be constant on an open arc. Thus the smooth differential closure is not automatically heat invariant. This does not refute closure or completeness of $\Kd$, which already includes positive heat features.

Exact derivatives can also be discontinuous in a weak record norm. On the circle let $b_m=1+m^{-1}\cos(m\theta)$. Its linear correlation is
\[
K_m(t)=2\pi+\pi m^{-2}e^{-m^2t}.
\]
Its uniform distance from $K_0=2\pi$ tends to zero, whereas $K'_m(0)=-\pi$. This only concerns derivative extraction from the specified linear records. Section~\ref{sec:weak} supplies the separate full nonlinear physical-output obstruction.

\section{Physical weak-contrast bounds and controls}\label{app:weak}
\subsection{Common global branch and quadratic cancellation}
Work on $X=C_b([0,\infty);C(M;\C))$, or bounded continuous $\C^m$ paths on a graph. This uses strong heat continuity on continuous functions, not on all $L^\infty$. Let
\[
E_\mu(t,s)=e^{-\int_s^t\mu(r)dr}H_{t-s},
\]
whose Volterra operator $\mathcal G_\mu$ has norm at most $1/\mu_*$. For $R=\mu_*/(4k)$, the mild map $\mathcal T_\epsilon(u)=\mathcal G_\mu(b_\epsilon f-\kappa u^2)$ satisfies
\[
\|\mathcal T_\epsilon(u)\|\le[(3/2)\rho+kR^2]/\mu_*\le5R/8,
\]
and its Lipschitz constant on the radius-$R$ ball is at most $2kR/\mu_*=1/2$. The contraction works uniformly in time, loss and generator, also for complex bounded forcing. Local semilinear uniqueness and regularity on each finite horizon identify the real smooth fixed point with the physical zero-state solution. No uniform higher spatial derivative bound is used.

Subtract the spatially constant solution $a$ and write $w=u_\epsilon-a$. Then
\[
w=\epsilon\mathcal G_\mu(\phi f)
-\kappa\mathcal G_\mu((u_\epsilon+a)w),
\]
so $\|w\|\le|\epsilon|B_*$. Conservation of the integral and mean-zero $\phi$ give, for $m=V^{-1}\int w$,
\[
m'+(\mu+2\kappa a)m=-\kappa\operatorname{mean}(w^2),\quad m(0)=0.
\]
Even for complex forcing, $\operatorname{Re}(\mu+2\kappa a)\ge\mu_*/2$. Variation of constants yields $\|m\|\le(2k/\mu_*)\epsilon^2B_*^2$. Finally
\[
y_\epsilon-Va=Vm+\epsilon\int\phi w,
\]
which proves the claimed constant. Equality of source and receiver perturbations is sufficient but not necessary: two mean-zero perturbations about constant ports obey the same estimate. An arbitrary fixed nonconstant receiver may instead see an order-$\epsilon$ term.

Uniform Picard convergence is holomorphic in $f$ on the complex Banach ball in $C_b([0,\infty);\C)$. Apply multivariate Cauchy to the response difference at $f=\sum_{j=1}^nz_jh_j$, $\|h_j\|\le1$, on $|z_j|<\rho/n$. The coefficient of $z_1\cdots z_n$ is the multilinear derivative itself: its $n!$ permutations cancel the Taylor factor $1/n!$. Increasing the interior radii gives the fixed-order bound in the main text.

\subsection{The two flat tori}
On $(\R/2\pi\Z)^2$ take
\[
\begin{aligned}
g_a&=a^2dx^2+a^{-2}dy^2,\qquad b_\epsilon=1+\epsilon\cos x,\\
A_a&=-a^{-2}\partial_{xx}-a^2\partial_{yy}.
\end{aligned}
\]
Volume is $V=4\pi^2$. Use only $a=1$ and $a=1/\sqrt2$, two fixed flat metrics. For $\epsilon>0$ the smooth generated algebra is precisely the smooth functions independent of $y$ and even in $x$: it contains $\cos x$, hence every $\cos(nx)$ by Chebyshev polynomials, and then their smooth Fourier limits. The converse follows from invariance of that closed algebra.

Its restricted spectrum is $\{n^2a^{-2}:n\ge0\}$, so the quotient gaps are 1 and 2. In the common coordinate $z=\cos x$, the measure is $V/[\pi\sqrt{1-z^2}]\,dz$ and the polynomial generator is $a^{-2}[z\partial_z-(1-z^2)\partial_{zz}]$. The smooth even-function description avoids a spurious closed smooth quotient-manifold assertion. These are finite-Fourier profiles, so Theorem~\ref{thm:finitespectral} applies in both systems.

Their correlations are
\[
K_{a,\epsilon}(t)=V[1+(\epsilon^2/2)e^{-a^{-2}t}],
\]
which differ for every positive contrast. Nevertheless their full nonlinear records approach each other quadratically. For $h=\sqrt{2/V}\cos x$, the two restricted heat maps at fixed $\tau>0$ also satisfy
\[
\|(H_1(\tau)-H_2(\tau))h\|_2=|e^{-\tau}-e^{-2\tau}|.
\]
Thus the phenomenon is not just an unbounded-generator norm. At zero contrast the quotient collapses to constants; no artificial positive gap is assigned to that limiting object.

The Gram matrix of the unrescaled marked features $1,b_\epsilon$ is
\[
V\begin{pmatrix}1&1\\1&1+\epsilon^2/2\end{pmatrix},\qquad
\det=V^2\epsilon^2/2.
\]
It diagnoses worsening conditioning, whereas the full-record bound is algorithm independent. Rescaling by inverse contrast amplifies errors and does not defeat that bound. Total port size stays substantial while its nonconstant information tends to zero.

The midpoint record need not be a physical noiseless model; the noise class permits arbitrary bounded additive error. The conclusion does not rule out fixed-contrast stochastic averaging, relative-error models, stronger derivative-sensitive norms, positive contrast margins, or larger forcing regimes.

\subsection{Finite controls and the single-mode restriction}
For a two-node graph of edge weight $w$, substituting $u=(a_g+\epsilon r,a_g-\epsilon r)$ gives exactly
\[
\begin{aligned}
a_g'+\mu a_g+\kappa a_g^2&=f-\kappa\epsilon^2r^2,\\
r'+(2w+\mu+2\kappa a_g)r&=f,\\
y&=2a_g+2\epsilon^2r.
\end{aligned}
\]
This is the C145 cancellation mechanism, not a new graph counterexample. Positive contrast gives the full two-point quotient, with gap $2w$.

Formula~\eqref{eq:logratio} follows by integrating $1/x$ along each positive interval between a true and perturbed contrast. If both contrasts exceed $m>\eta$, its bound is $2\eta/[(t_2-t_1)(m-\eta)]$. A lower contrast bound and upper rate bound provide such an $m$ in the single-exponential family. Baseline error must be added to $\eta$.

For an explicit limitation let
\[
L_3=\begin{pmatrix}1&-1&0\\-1&2&-1\\0&-1&1\end{pmatrix},
\qquad\begin{aligned}
q_1&=(1,0,-1)/\sqrt2,\\
q_3&=(1,-2,1)/\sqrt6.
\end{aligned}
\]
The vectors have eigenvalues 1 and 3. System A uses $(2\log2)L_3$ and $b_A=1+\epsilon q_1$; system B uses $(\log2)L_3$ and
\[
b_B=1+\epsilon(\sqrt{1/6}\,q_1+\sqrt{4/3}\,q_3).
\]
For $0<\epsilon\le1/2$ both profiles are positive with three distinct values, hence full three-point quotients. The second perturbation has uniform norm $2\sqrt2/3<1$. The quotient gaps are $2\log2$ and $\log2$, but the correlations
\[
3+\epsilon^2 4^{-t},\qquad
3+\epsilon^2[(1/6)2^{-t}+(4/3)8^{-t}]
\]
agree at $t=1,2$, with contrasts $\epsilon^2/4,\epsilon^2/16$, and differ at $t=3$ by $-\epsilon^2/128$. This only defeats those two prescribed exact linear samples as a general gap identifier, not every two-sample design or the full nonlinear record.

\section{The physical hidden-block realization}\label{app:hiddenrealization}
The edge weights of~\eqref{eq:Ahidden} are
\begin{equation}\label{eq:weights5}
\begin{aligned}
w_{12}&=(\beta-3)/2,\\
(w_{13},w_{14},w_{15})&=(13/10-\gamma,1+2\gamma,7/10-\gamma),\\
(w_{23},w_{24},w_{25})&=(13/10+\gamma,1-2\gamma,7/10+\gamma),\\
w_{34}&=(5\alpha-13)/15,\\
w_{35}&=(11-\alpha)/6,\qquad w_{45}=(5\alpha-7)/15.
\end{aligned}
\end{equation}
They are at least $1/2$ on $\Theta$. Symmetry, zero row sums and negative off-diagonals give a connected weighted Laplacian. Orthogonality of the basis gives~\eqref{eq:actions5} and the hidden block~\eqref{eq:Hhidden}; no spectral simplicity is assumed, since visible and hidden eigenvalues may coincide.

For unmarked weighted isomorphisms, vertex 3 has the unique largest degree
\[
22/5+(\alpha-5)/6\in[263/60,53/12],
\]
and vertex 5 the unique smallest degree
\[
18/5+(\alpha-5)/6\in[43/12,217/60].
\]
The other degrees are $4+(\beta-5)/2$ for 1 and 2, and $4+2(\alpha-5)/3$ for 4, strictly between those ranges. An isomorphism fixes 3 and 5. The difference of weights to them is $-2/5$ for vertex 4 and $3/5$ for 1 and 2, so 4 is fixed too. The remaining swap of 1 and 2 reverses $\gamma$, excluded on its positive branch. The edge formulas then recover $\alpha,h,\beta$. This proves the stronger unmarked weighted assertion; all unweighted supports remain complete.

For the cubic formula, the ordinary state coefficients satisfy
\[
\begin{aligned}
u_1'+(A+\mu I)u_1&=bq,\\
u_2'+(A+\mu I)u_2&=-\kappa u_1^2,\\
u_3'+(A+\mu I)u_3&=-2\kappa u_1u_2.
\end{aligned}
\]
The $z$ coefficient of $e^{-(A+\mu I)t}b$ is $g(t)$ in~\eqref{eq:cubickernel}. For $p,q\in K$, the identities $x^2=6e+x$, $xz=-2z$ and the displayed $z^2$ give
\[
\langle r,pq\rangle=2p_zq_z,\qquad\langle d,pq\rangle=0.
\]
Thus the hidden part of $u_1^2$ is $v_q^2r/3$. Propagating that term in $u_2$, then pairing $u_1u_2$ with the backward receiver, gives exactly~\eqref{eq:cubickernel}, including $4\kappa^2/3$. The visible part contributes only parameter-independent terms. This derivation uses physical coordinates and the fixed coordinatewise reaction, rather than an unconstrained quadratic tensor.

\section{Uniform passage to three readings}\label{app:design}
All matrix norms in this appendix are induced infinity norms unless explicitly marked as a 2-norm; vector norms are maximum norms. Parameter derivatives are with respect to $(\alpha,h,\beta)$.

\paragraph{Proof dependencies.}
The five steps are global moment separation, cubic time coefficients, one smooth waveform, the higher-amplitude tail, and global physical separation. After the normalizer in~\eqref{eq:normalizer}, the three approximation stages bound the parameter derivative of the error by
\[
\underbrace{\frac1{8L_M}}_{\text{time}}
+\underbrace{\frac1{8L_M}}_{\text{turn-on}}
+\underbrace{\frac1{4L_M}}_{\text{amplitude}}
=\frac1{2L_M}.
\]
Segment integration on the convex parameter box then preserves half the moment separation. Neither the moment image nor the physical data image is assumed convex. Here $\varepsilon$ is the waveform turn-on width, unrelated to the port-contrast parameter of Section~\ref{sec:weak}; $q$ is the physical forcing waveform, not the gauged reaction profile of Section~\ref{sec:access}.

\subsection{Cubic coefficient extraction and moment conditioning}
For the auxiliary constant direction $q=1$, Taylor multiplication of~\eqref{eq:cubickernel} gives
\begin{equation}\label{eq:jetB}
C_{\theta,1}(t)=\text{common terms}
+\sum_{j=1}^3(BM(\theta))_j t^{9+j}+R_\theta(t),
\end{equation}
where $R_\theta=O(t^{13})$ and the lower triangular matrix has nonzero entries
\begin{equation}\label{eq:Bentries}
\begin{aligned}
B_{11}&=-1/125000,\\
B_{21}&=(67\mu+290)/4812500,\\
B_{22}&=9/9625000,\\
B_{31}&=-(14410\mu^2+125425\mu+276007)/1155000000,\\
B_{32}&=-3(83\mu+340)/154000000,\\
B_{33}&=-3/30800000.
\end{aligned}
\end{equation}
For completeness its inverse $J=B^{-1}$ has entries
\begin{equation}\label{eq:Jentries}
\begin{aligned}
J_{11}&=-125000,\\
J_{21}&=250000(67\mu+290)/9,\quad J_{22}=9625000/9,\\
J_{31}&=-10000(4465\mu^2+36275\mu+72331)/3,\\
J_{32}&=-1925000(83\mu+340)/9,\quad J_{33}=-30800000/3.
\end{aligned}
\end{equation}
To verify the coefficient origin directly, expand
$[e^{-\tau H}]_{11}=\sum_{n\ge0}(-1)^nM_n\tau^n/n!$, with $M_0=1$. The first appearance of $M_n$ after the two integrations is
\[
\frac{(-1)^n648M_n}{1250(n+5)!(n+8)(n+9)}t^{n+9}.
\]
The leading common coefficient is $3t^9/50000$. Expanding $g$ and its integral through the additional degrees gives every off-diagonal entry of~\eqref{eq:Bentries}. The retained exact suite independently uses the original five-coordinate ODE recurrence through forcing degree 3 and time degree 12, with general $\mu,\kappa$, as a finite algebraic check. It is not the proof of the analytic tail below.

For $d_M=\|M(\theta)-M(\theta')\|_\infty$, direct pairwise algebra yields
\[
|\Delta\alpha|\le d_M,\qquad|\Delta h|\le(56/5)d_M.
\]
Subtract $M_3=\alpha^3+(2\alpha+\beta)h$, isolate $h\Delta\beta$, and use $h\ge3/25$. This gives
\[
|\Delta\beta|\le
\frac{1+3(51/10)^2+2(12/25)+(153/10)(56/5)}{3/25}\,d_M.
\]
Thus $\|\Delta\theta\|_\infty\le L_Md_M$ with $L_M=25135/12$, and direct row sums give $\sup_\Theta\|DM\|_\infty\le9477/100$.

If $G=M+E$ is $C^1$ near $\Theta$ with $\sup\|DE\|\le1/(2L_M)$, integrate along the straight segment in $\Theta$ to obtain
\begin{equation}\label{eq:globalperturb}
\frac{\|\Delta\theta\|}{2L_M}\le\|\Delta G\|\le95\|\Delta\theta\|.
\end{equation}
This uses the convex parameter box, not a convex moment image, and proves a global pairwise conclusion rather than merely local invertibility.

\subsection{The time remainder}
Set
\begin{equation}\label{eq:timeconstants}
D=3/2,\quad L=\mu+5+\sqrt{3/5},\quad
S=De^{3L}/125000.
\end{equation}
The hidden eigenvalues lie between $4.9-\sqrt{0.48}>0$ and $5.1+\sqrt{0.48}<6$. Also
\[
\|\partial_\alpha H\|_2=\|\partial_\beta H\|_2=1,
\quad\|\partial_hH\|_2=1/(2\sqrt h)<D.
\]
Duhamel and the explicit visible kernel give, for complex $z$,
\[
|g(z)|\le(3/5)|z|e^{L|z|},\quad
|v_1(z)|\le(3/10)|z|^2e^{L|z|},
\]
\[
\|\partial_j e^{-zH}\|_2\le D|z|e^{6|z|}.
\]
Parameterize the cubic integral on $|t|=1$ by $u=at,s=bt$, $0\le b\le a\le1$. Its exponential exponent is at most
\[
L+2Lb+(\mu+6)(a-b)\le3L,
\]
because $2L(1-a)+(2L-\mu-6)(a-b)\ge0$. The remaining integral is
\[
\int_0^1(1-a)a^2\int_0^a b^4(a-b)\,db\,da=1/2700.
\]
With the prefactor $D(3/5)^4/6$ this proves $|\partial_jC_{\theta,1}(t)|\le S$ on the unit circle. Its entire complex-time dependence permits Cauchy's coefficient estimate, hence
\begin{equation}\label{eq:timeremainder}
|\partial_jR_\theta(t)|\le St^{13}/(1-t),\qquad 0\le t<1.
\end{equation}
This applies only to the cubic auxiliary constant-direction coefficient, not to time analyticity of a compactly supported smooth pulse or the full nonlinear physical state.

Let $W$ have rows $(j^{10},j^{11},j^{12})$, $j=1,2,3$. Then
\[
W^{-1}=\begin{pmatrix}
3&-3/1024&1/59049\\
-5/2&1/256&-1/39366\\
1/2&-1/1024&1/118098
\end{pmatrix},
\]
and $w=\|W^{-1}\|_\infty=181576699/60466176$. Set $R_B=\|B^{-1}\|_\infty$ and $C=3^{14}R_BwS$. Choose
\begin{equation}\label{eq:Tchoice}
0<T\le\min\{1/6,(16L_MC)^{-1}\}.
\end{equation}
Define, in this order,
\begin{equation}\label{eq:normalizer}
\begin{aligned}
N&=B^{-1}\diag(T^{-10},T^{-11},T^{-12})W^{-1},\\
N_0&=R_BwT^{-12}\ge\|N\|_\infty.
\end{aligned}
\end{equation}
The leading sample vector is $W\diag(T^{10},T^{11},T^{12})B\Delta M$, so these factors cannot be commuted. After applying $N$,~\eqref{eq:timeremainder} bounds the induced derivative norm by
\[
3N_0\frac{S(3T)^{13}}{1-3T}
=\frac{CT}{1-3T}\le\frac1{8L_M}.
\]
The extra factor 3 from the three parameter derivatives is included in $3^{14}$.

\subsection{One smooth physical waveform}
Put $U=D(3/5)^4/2=243/2500$ and choose
\begin{equation}\label{eq:epschoice}
0<\varepsilon\le\min\{T/4,[24L_MN_0U(3T)^9]^{-1}\}.
\end{equation}
For a smooth step $\sigma$ equal to zero on $(-\infty,0]$ and one on $[1,\infty)$, with values in $[0,1]$, take
\begin{equation}\label{eq:pulsechoice}
q(t)=\sigma\left(\frac{t-\varepsilon/2}{\varepsilon/2}\right)
      \sigma\left(\frac{7T/2-t}{T/2}\right).
\end{equation}
It has compact support in $(0,4T)$, rises by $\varepsilon$, and is one through $3T$. The late taper is causally irrelevant to all readings. On $0\le t\le3T$,
\[
|g(t)|\le3t/5,\quad |v_q(t)|,|v_1(t)|\le3t^2/10,
\]
\[
|v_q(t)-v_1(t)|\le3t\varepsilon/5,
\quad\|\partial_je^{-tH}\|_2\le Dt.
\]
The discrepancy uses $\|q-1\|_{L^1(0,3T)}\le\varepsilon$; it is not asserted after switch-off. Expanding the cubic product difference gives
\[
\begin{aligned}
&|v_q(u)v_q(s)^2-v_1(u)v_1(s)^2|\\
&\qquad\le[(27/500)us^4+(27/250)u^2s^3]\varepsilon.
\end{aligned}
\]
Multiply by $(4/3)(3/5)(t-u)D(u-s)$ and integrate. The two geometric integrals are $t^9/2160$ and $t^9/1440$, yielding $Dt^9\varepsilon/12500\le Ut^9\varepsilon$. The normalized derivative error is therefore at most
\[
3N_0U(3T)^9\varepsilon\le1/(8L_M).
\]
This compares cubic parameter derivatives. First and second amplitude orders have identically zero parameter derivative for either waveform, so no artificial $\varepsilon/\delta^2$ loss is needed.

\subsection{All higher amplitude orders}
Let $k=|\kappa|$, $R=\mu/(8k)$ and $\rho=\mu^2/(128k)$. For real $\theta$ and complex $|a|\le\rho$, the graph heat operator is a contraction on complex $\ell^\infty$. The mild map on the radius-$R$ path ball satisfies
\[
(2\rho+kR^2)/\mu=R/4,\qquad2kR/\mu=1/4.
\]
It supplies a unique global bounded solution. For real $a\ge0$ and $q\ge0$, at a zero coordinate the derivative is $\sum_{j\ne i}w_{ij}u_j+b_i a q\ge0$. Thus the nonnegative orthant is invariant for either sign of $\kappa$; ODE uniqueness identifies the fixed point with the physical branch, and its bound prevents small-regime blowup.

The physical parameter derivatives obey
\[
\|\partial_\alpha A\|_\infty=4/3,\quad
\|\partial_h A\|_\infty\le5/3,\quad
\|\partial_\beta A\|_\infty=1.
\]
Writing $J_*=5/3$ and differentiating the mild equation gives
\[
\|\partial_ju\|\le J_*R/\mu+\tfrac14\|\partial_ju\|,
\]
so $\|\partial_ju\|\le J_*/(6k)$. Since $\|b\|_1=7$, put $P=35/(18k)$ to bound $|\partial_jy|$.

For regularity, $A_\theta$ extends $C^1$ to a real neighborhood of $\Theta$ retaining positive weights and $h>0$. Uniform Picard iteration is holomorphic in complex amplitude. It is $I-D_u\mathcal T$, not $D_u\mathcal T$, that has a Neumann-series inverse, since $\|D_u\mathcal T\|\le1/4$. Thus the solution is $C^1$ in real parameters, and it and its parameter derivatives are holomorphic in amplitude. Cauchy on interior circles followed by increasing radii gives $|\partial_jy_n|\le P\rho^{-n}$, uniformly in parameters and time. No complex extension of the parameter box is required.

Choose
\begin{equation}\label{eq:deltachoice}
0<\delta\le\min\{\rho/2,\kappa^2\rho^4/(24L_MPN_0)\}.
\end{equation}
Then the normalized derivative contribution of all $n\ge4$ is at most
\[
\frac{3N_0P}{\kappa^2\delta^3}\sum_{n\ge4}(\delta/\rho)^n
\le\frac{6N_0P\delta}{\kappa^2\rho^4}\le\frac1{4L_M}.
\]
The time, pulse and amplitude budgets total $1/(2L_M)$.

\subsection{Global inversion and conditional error}
Fix a known reference $\theta_*\in\Theta$ and set
\[
G(\theta)=M(\theta_*)+(\kappa^2\delta^3)^{-1}
N[F_\delta(\theta)-F_\delta(\theta_*)].
\]
Common lower-order coefficients cancel. The preceding bounds give $G=M+E$, $E(\theta_*)=0$, and $\sup\|DE\|\le1/(2L_M)$. Equation~\eqref{eq:globalperturb} proves~\eqref{eq:rawlower}. The reference is known-model calibration, not a fourth experiment; approximate reference evaluation still requires an error certificate.

For~\eqref{eq:error3}, compare the approximate residual at $\widehat\theta$ with its value at the true parameter and apply the triangle inequality twice. This gives
\[
\|F_\delta(\widehat\theta)-F_\delta(\theta)\|_\infty
\le2\eta+2\varepsilon_f+\varepsilon_{\rm opt}.
\]
Use~\eqref{eq:rawlower} and the box diameter $9/25$. Continuity on the compact box ensures existence of a residual minimizer, not a certified optimization implementation. Projection onto the nonconvex data image is neither assumed nor needed.

Three readings are dimensionally minimal for a fixed continuous map identifying the entire box: a continuous injection from its open interior to $\R^m$, $m<3$, followed by appending zeros would violate invariance of domain in $\R^3$. This standard argument does not address discontinuous encodings, unspecified adaptive designs or total laboratory cost. In Sontag's convention different sampling times count as different experiments~\cite[Remark 1.2]{sontag}.

\section{One-parameter physical inverses and their boundaries}\label{app:curves}
\subsection{Positive hidden coupling}
The earlier subfamily $\alpha=\beta=5$, $\gamma=c\in[1/10,1/5]$ has simple spectrum
\[
0,\quad5\pm\sqrt{3/5},\quad5\pm\sqrt{12}\,c.
\]
Its changing hidden spectrum distinguishes weighted graphs, but its quotient spectral gap remains $5-\sqrt{3/5}$. Fix $\mu>0$, $T_*>0$ and a nonzero $q\in C_c^\infty((0,T_*))$ with $0\le q\le1$. In~\eqref{eq:cubickernel} the hidden return is $e^{-5\tau}\cosh(\sqrt{12}c\tau)$. Therefore
\begin{equation}\label{eq:mcoupling}
\begin{aligned}
y_3'(c)={}&\frac{4\kappa^2}{3}\int_0^{T_*}g(T_*-t)v_q(t)
\int_0^t e^{-(\mu+5)(t-s)}v_q(s)^2\\
&\hspace{4em}\cdot\sqrt{12}(t-s)\sinh(\sqrt{12}c(t-s))\,ds\,dt.
\end{aligned}
\end{equation}
The integrand is nonnegative everywhere and strictly positive on a positive-measure triangle following a positive interval of the pulse. It increases with positive $c$, so $m=y_3'(1/10)>0$ is a uniform margin on this fixed interval. The margin is not uniform over all possible nonzero pulses.

To pass to a finite amplitude, let $B_c=dr^\top+rd^\top$, $\|B_c\|_\infty=4$, and $r_0=\mu/8$. A complex perturbation $\zeta$ about a real $c$ has damped semigroup norm at most $e^{-(\mu-4|\zeta|)t}\le e^{-\mu t/2}$ for $|\zeta|\le r_0$. With $R=\mu/(8k)$ and $\rho=\mu^2/(128k)$, the mild map has image bound $R/2$ and contraction factor $1/2$. Its output is bounded by $M_*=7R$. Uniform Picard iteration on the open polydisc and interior Cauchy circles yield
\[
|y_n'(c)|\le M_*/(r_0\rho^n).
\]
Consequently, for
\[
0<\delta\le\min\{\rho/2,mr_0\rho^4/(4M_*)\},
\]
the actual scalar map $F_\delta(c)=y_c(\delta q;T_*)$ satisfies $F_\delta'(c)\ge m\delta^3/2$. This is one fixed nonnegative pulse and one terminal observation, not a measured derivative. The physical positivity and uniqueness argument used above applies here too.

For an exact forward map, clipping noisy scalar data to the interval $F_\delta([1/10,1/5])$ and inverting gives error at most $\min\{1/10,2\eta/(m\delta^3)\}$. For a continuous approximation with uniform error $\varepsilon_f$ and an $\varepsilon_{\rm opt}$ residual minimizer in the parameter interval, the bound is
\[
\min\{1/10,[4(\eta+\varepsilon_f)+2\varepsilon_{\rm opt}]/(m\delta^3)\}.
\]
No monotonicity of the approximate map is required.

Swapping vertices 1 and 2 takes $c$ to $-c$ while fixing $b$ and the coordinatewise reaction. The entire nonlinear response is therefore even in $c$. For any fixed finite collection of controls/readings in a common analytic small regime around zero, $\|F(c)-F(0)\|=O(c^2)$. A Lipschitz inverse for $c$ through zero would require $c\le L\|F(c)-F(0)\|$, a contradiction as $c\downarrow0$. This does not exclude a squared-parameter or H\"older inverse, or different adaptive designs.

\subsection{Constant spectrum with changing return weights}
On the curve in Corollary~\ref{cor:isospectral},
\[
\begin{aligned}
(H_s-5I)^2&=(27/100)I,\\
\det(\lambda I-H_s)&=\lambda^2-10\lambda+2473/100.
\end{aligned}
\]
The full graph spectrum is $0,5\pm\sqrt{3/5},5\pm\sqrt{27/100}$. Every edge is at least $11/20$. The return formula in the main text follows by separating even and odd powers of $H_s-5I$. Its derivative in $s$ is
\[
-e^{-5t}\sinh(\nu t)/\nu<0\quad(t>0).
\]
Substitute into~\eqref{eq:cubickernel}. The other factors have nonnegative product and are nonzero on a positive-measure region for an active nonnegative pulse. Thus $y_3(s)$ is exactly affine with slope $-D_q<0$, including the factor $\kappa^2$ in $D_q$.

Using the same $\rho,P$ as in Appendix~\ref{app:design}, $\|\theta'(s)\|_1\le11/5$ bounds the higher-order derivative tail by $(22P/5)\delta^4/\rho^4$ for $\delta\le\rho/2$. Hence
\[
0<\delta\le\min\{\rho/2,5D_q\rho^4/(44P)\}
\]
makes the actual output slope at most $-D_q\delta^3/2$. This proves the one-reading physical inverse on the known curve. It has its own fixed pulse and observation time, and no practical noise guarantee is inferred. The uniquely maximal weighted degree $22/5+s/6$ already distinguishes its unmarked weighted graphs, despite their fixed spectrum.

\end{document}